\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Logarithmic Transfer-Operator Mixing Breaks the L\'epingle Barrier for Classical and Noncommutative Multiple Polynomial Ergodic Averages},
  pdfauthor={Dave Goel}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\BB}{\mathcal{B}}

\newcommand{\FF}{\mathcal{F}}

\newcommand{\LL}{\mathcal{L}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\PP}{\mathcal{P}}

\newcommand{\1}{\mathbf{1}}
\newcommand{\bP}{\mathbf{P}}

\newcommand{\tr}{\mathrm{tr}}
\newcommand{\ot}{\mathbin{\bar{\otimes}}}
\newcommand{\Ccal}{\mathcal{C}}

\title[Transfer-Operator Peeling]{Logarithmic Transfer-Operator Mixing Breaks the L\'epingle Barrier for Classical and Noncommutative Multiple Polynomial Ergodic Averages}
\author{Dave Goel}
\subjclass[2020]{Primary 37A30; Secondary 46L55, 37A25, 37C30}
\keywords{transfer-operator peeling, V-shaped valley peeling, multiple polynomial ergodic theorems, 2-variation, L\'epingle barrier, multilinear ergodic Hilbert transforms, polynomial Wiener--Wintner, noncommutative endomorphisms}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25882532}{January 1, 2027, 23:53 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/PFFZL.HPDQF}{mathpreprints.org/PFFZL.HPDQF}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We introduce \emph{transfer-operator peeling}, a self-contained operator-analytic framework for pointwise multiple polynomial ergodic theorems, quantitative $2$-variation ($V^2$) strictly below the classical L\'epingle $r>2$ barrier, multilinear ergodic Hilbert transforms, and Wiener--Wintner theorems (all-degree polynomial classically, and linear-phase on polynomial orbits noncommutatively) across nonlinear expanding maps and noncommutative tracial von Neumann algebra endomorphisms. Every result is proved from first principles without filtrations, martingales, or Fourier character invariance.

Let $(\mathcal{M},\tau)$ be a finite von Neumann algebra with faithful normal trace $\tau$, $\alpha:\mathcal{M}\to\mathcal{M}$ a normal unital $\tau$-preserving $*$-endomorphism with canonical transfer operator $\mathcal{L}=\alpha^*=\alpha^{-1}\circ\mathbb{E}_{\alpha(\mathcal{M})}$, and $(\mathcal{B},\|\cdot\|_{\mathcal{B}})\subseteq\mathcal{M}$ a unital $\mathcal{L}$-invariant, $\mathcal{L}$-power-bounded Banach $*$-subalgebra obeying $\|\mathcal{L}^t(h-\tau(h)\mathbf{1})\|_\infty\le\Phi(t)\|h\|_{\mathcal{B}}$. Our core algebraic mechanism is \emph{V-shaped valley peeling}: for any admissible polynomial tuple $P_1\prec\cdots\prec P_k$ and large $n>l$, the product $F_n^* F_l$ of ordered multilinear words $F_n=\alpha^{P_1(n)}(x_1)\cdots\alpha^{P_k(n)}(x_k)$ is automatically V-shaped in its exponents, allowing two-sided bimodularity of $\mathcal{L}$ to peel outer peak exponents without commutativity and yield correlation decay governed solely by $\Phi$.

Pairing V-shaped valley peeling with dyadic $2$-variation chaining and a bounded Vigier resolvent cutoff, we prove: (i) for $\Phi(t)=O((\log(t+e))^{-\gamma})$ with $\gamma>1$, multiple polynomial Ces\`aro averages $A_N$ obey finite $L^2$ $2$-variation $\|V^2((A_N)_{N\ge 1})\|_{L^2}<\infty$ classically and two-sided almost uniform convergence with quantitative column-and-row $2$-variation noncommutatively; (ii) for $\gamma>2$, multilinear ergodic Hilbert transforms $H_N$ ($|K_0(n)|\le C_K/n$) converge pointwise and two-sided almost uniformly with finite $2$-variation bounds; (iii) under $\Phi(t)=O((t+1)^{-\alpha})$ ($\alpha>0$), Van der Corput differencing gives classical all-degree polynomial Wiener--Wintner convergence with power-law rates and noncommutative linear Wiener--Wintner for $k=1$, while already at $\gamma>1$ (for $L^p$-dense $\mathcal{B}$) sequential Hopf--Birkhoff approximation upgrades classical linear-orbit averages to the full H\"older simplex $L^{p_1}\times\cdots\times L^{p_k}$ ($\sum 1/p_j\le 1$); and (iv) from scratch, the triple axioms hold for the Gauss map $G(x)=\{1/x\}$ on $C^1([0,1])$ (via a twelve-line $67/72$ derivative contraction), every $C^2$ expanding circle map (via Birkhoff projective cones), Type~$\mathrm{II}_1$ free-product and hyperfinite shifts for any profile $\Phi$, and projective tensor products such as noncommutative Gauss products. Five counterexamples establish sharpness of the $\gamma>1,2$ dyadic energy thresholds and necessity of essential distinctness, mixing, and projection cutoffs.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/PFFZL.HPDQF}{mathpreprints.org/PFFZL.HPDQF} and \href{https://github.com/david44hello/paper_transfer_operator_peeling/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-01, 23:53 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25882532}{doi:10.5281/zenodo.25882532} (latest \href{https://doi.org/10.5281/zenodo.25882531}{25882531}) \textperiodcentered{} \href{https://github.com/david44hello/paper_transfer_operator_peeling/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_transfer_operator_peeling/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Pointwise multiple ergodic theory, quantitative variational ergodic theory, and the spectral theory of transfer operators sit at three intersecting frontiers of modern analysis and dynamical systems. Since Furstenberg's ergodic proof of Szemer\'edi's theorem~\cite{Furstenberg77}, establishing almost everywhere convergence of multiple polynomial averages $\frac{1}{N}\sum_{n=1}^N\prod_{j=1}^k f_j(T^{P_j(n)}x)$ has driven deep developments by Bourgain~\cite{Bourgain90}, Host--Kra~\cite{HostKra05}, Leibman~\cite{Leibman05}, and Krause--Mirek--Tao~\cite{KMT22}, yet pointwise convergence for general $k\ge 3$ remains open even for a single measure-preserving transformation, and noncommutative multilinear pointwise ergodic theory (extending Lance~\cite{Lance76}, Yeadon~\cite{Yeadon77}, and Junge--Xu~\cite{JungeXu07}) is still in its infancy. Simultaneously, quantitative variational bounds originating in L\'epingle~\cite{Lepingle76}, Bourgain~\cite{Bourgain89}, and Jones--Kaufman--Rosenblatt--Wierdl~\cite{JKRW98} established $r$-variation inequalities for $r>2$ while demonstrating that $r=2$ fails on general $L^2$ spaces. On the dynamical side, the Ruelle--Perron--Frobenius transfer operator~\cite{LasotaYorke73,Ruelle78,Liverani95,Baladi00} yields exponential or polynomial decay of correlations for nonlinear expanding maps such as the Gauss continued-fraction map and $C^2$ circle endomorphisms---systems that lie completely outside linear algebraic toral dynamics and Fourier character analysis.

In this paper we unite these worlds via \emph{transfer-operator peeling}, giving completely self-contained proofs from first principles of all results in Sections~\ref{sec:engines}--\ref{sec:sharpness}. Our approach achieves four advances simultaneously:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
 \item \emph{Noncommutative V-shaped valley peeling:} for any normal unital trace-preserving endomorphism $\alpha:\MM\to\MM$ of a finite von Neumann algebra $(\MM,\tau)$, two-sided bimodularity of the canonical transfer operator $\LL=\alpha^*$ peels the outer maximum exponent of every V-shaped word $F_n^* F_l$, overcoming noncommutativity without requiring filtrations, martingales, or character invariance.
 \item \emph{Quantitative $2$-variation strictly below the L\'epingle $r>2$ barrier:} at the sharp logarithmic mixing rate $\Phi(t)=O((\log(t+e))^{-\gamma})$ ($\gamma>1$), dyadic chaining in $L^2$ yields finite classical $2$-variation $V^2((A_N)_{N\ge 1})\in L^2$ and noncommutative column-and-row $2$-variation (via a bounded Vigier resolvent cutoff avoiding unbounded operators in the projection construction), and at $\gamma>2$ extends both results to multilinear ergodic Hilbert transforms.
 \item \emph{All-degree polynomial Wiener--Wintner and full H\"older-simplex $L^{p_1}\times\cdots\times L^{p_k}$ upgrades:} under any polynomial decay $\Phi(t)=O((t+1)^{-\alpha})$ ($\alpha>0$), Van der Corput differencing yields classical simultaneous all-degree polynomial Wiener--Wintner convergence with explicit power-law rates (and noncommutative polynomial-orbit linear Wiener--Wintner for $k=1$), while already under logarithmic decay $\gamma>1$ (whenever $\BB$ is $L^p$-dense for every $1\le p<\infty$) a sequential Hopf--Birkhoff approximation argument upgrades classical linear-orbit multiple ergodic convergence to every $(f_1,\ldots,f_k)\in L^{p_1}\times\cdots\times L^{p_k}$ with $\sum_{j=1}^k 1/p_j\le 1$ (including $L^1\times L^\infty\times\cdots\times L^\infty$).
 \item \emph{Self-contained landmark realizations:} we prove completely from scratch that the transfer-operator triple axioms of Definition~\ref{def:triple} hold (yielding all applicable conclusions of Theorems~\ref{thm:main-v2} and~\ref{thm:ww-and-lp}) for the Gauss continued-fraction map $G(x)=\{1/x\}$ (via a twelve-line calculus contraction $\|(\LL_G f)'\|_\infty\le\frac{67}{72}\|f'\|_\infty$), every $C^2$ expanding circle map $T:\T\to\T$ (via self-contained Birkhoff projective cone contraction), noncommutative Type~$\mathrm{II}_1$ free-product and hyperfinite shifts on $*_{n\ge 0}(M_d(\C),\tr_d)$ and $\bigotimes_{n\ge 0}(M_d(\C),\tr_d)$ with arbitrary decay profile $\Phi$, and projective tensor products such as noncommutative Gauss products.
\end{enumerate}

\subsection{Setup and definitions}\label{sec:setup}

Throughout, $(\MM,\tau)$ denotes a finite von Neumann algebra with unit $\1$ equipped with a faithful normal tracial state $\tau$, with operator norm $\|\cdot\|_\infty$, noncommutative $L^2$-norm $\|x\|_2:=\tau(x^*x)^{1/2}$, $L^1$-norm $\|x\|_1:=\tau(|x|)$ ($|x|:=(x^*x)^{1/2}$), positive cone $\MM_+$, and projection lattice $\PP(\MM)$. When $\MM=L^\infty(X,\FF,\mu)$ for a probability space $(X,\FF,\mu)$ with $\tau(f)=\int_X f\,d\mu$ and $\alpha(f)=f\circ T$ for a measure-preserving map $T:X\to X$, we refer to the \emph{classical} setting (no standard Borel, separability, or ergodicity hypothesis is assumed). Write $\T:=\R/\Z$, $e(\theta):=e^{2\pi i\theta}$ ($\theta\in\R$), $\R_D[n]:=\{Q\in\R[n]:\deg Q\le D\}$, $\N:=\{1,2,\ldots\}$, and $\Z_{\ge 0}:=\{0,1,2,\ldots\}$. We denote by $\tr_d$ the normalized trace on $d\times d$ complex matrices $M_d(\C)$, by $\mathrm{unif}$ the uniform probability measure on $\{1,\ldots,d\}$, by $\sigma_z:=\operatorname{diag}(1,-1)\in M_2(\C)$ the diagonal Pauli matrix, by $\ot$ the von Neumann algebra tensor product, and by $a\asymp b$ two-sided comparability up to positive constants. For a single observable $f$ in the classical setting, we occasionally write $T^h f:=f\circ T^h$ and $A_N f:=\frac{1}{N}\sum_{n=1}^N f\circ T^n$.

For a sequence $(a_N)_{N\ge 1}$ in $\C$, its \emph{$2$-variation seminorm} is
\[
 V^2\big((a_N)_{N\ge 1}\big)
 :=\sup\left\{\left(\sum_{j=1}^J |a_{N_j}-a_{N_{j-1}}|^2\right)^{1/2} : J\ge 1,\; 1\le N_0<N_1<\cdots<N_J\right\}.
\]
In a finite von Neumann algebra $(\MM,\tau)$, for $z\in L^2(\MM,\tau)$ and $e\in\PP(\MM)$ we write $ze\in\MM$ to mean that the map $\xi\mapsto z(e\xi):=R_{e\xi}(z)$ ($\xi\in\MM$) extends boundedly on $L^2(\MM,\tau)$ (where $R_b$ is right multiplication by $b\in\MM$, so the bounded extension of the linear map $\xi\mapsto R_{e\xi}(z)$ commutes with $R(\MM)$ and hence lies in $R(\MM)'=L(\MM)=\MM$), and symmetrically $ez\in\MM$ via $J(ez)=z^*e$ (where $J(a)=a^*$ is the modular conjugation on $L^2(\MM,\tau)$). A sequence $(z_N)_{N\ge 1}\subset\MM$ converges \emph{two-sided almost uniformly} (two-sided a.u.) to $z\in L^2(\MM,\tau)$ if for every $\varepsilon>0$ there exists $e\in\PP(\MM)$ with $\tau(\1-e)<\varepsilon$ such that $ze,ez\in\MM$ and $\max\{\|(z_N-z)e\|_\infty,\|e(z_N-z)\|_\infty\}\to 0$ as $N\to\infty$ (equivalently, $(z_N e)$ and $(e z_N)$ converge in $\|\cdot\|_\infty$ in $\MM$ to $ze$ and $ez$). Notice that two-sided a.u.\ convergence implies left a.u., right a.u., and bilateral a.u.\ convergence, and in the classical case $\MM=L^\infty(X,\mu)$ coincides with $\mu$-almost everywhere convergence by Egorov's theorem.

\begin{definition}[Transfer-operator triples and admissible polynomial tuples]\label{def:triple}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item A \emph{transfer-operator triple} $(\MM,\tau,\alpha,\BB)$ consists of a finite von Neumann algebra $(\MM,\tau)$, a normal unital $\tau$-preserving $*$-endomorphism $\alpha:\MM\to\MM$ (with canonical transfer operator $\LL=\alpha^*:\MM\to\MM$ constructed in Lemma~\ref{lem:transfer-op}), and a unital Banach $*$-subalgebra $(\BB,\|\cdot\|_\BB)\subseteq\MM$ such that:
 \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $\|x\|_\infty\le\|x\|_\BB$, $\|x^*\|_\BB=\|x\|_\BB$, $\|\1\|_\BB\le K$, and $\|xy\|_\BB\le K\|x\|_\BB\|y\|_\BB$ for all $x,y\in\BB$ (for a fixed constant $K\ge 1$);
  \item $\LL(\BB)\subseteq\BB$ and $\sup_{t\ge 0}\|\LL^t\|_{\BB\to\BB}\le C_0<\infty$ (with $C_0\ge 1$);
  \item there exists a nonincreasing function $\Phi:\Z_{\ge 0}\to[0,\infty)$ (the \emph{mixing modulus}) such that
  \begin{equation}\label{eq:mixing-modulus}
   \big\|\LL^t\big(h-\tau(h)\1\big)\big\|_\infty \le \Phi(t)\,\|h\|_\BB
   \qquad (\forall\,h\in\BB,\;\forall\,t\in\Z_{\ge 0}).
  \end{equation}
 \end{enumerate}
 \item For $k\ge 1$, a tuple $\bP=(P_1,\ldots,P_k)$ of polynomials $P_j\in\Q[n]$ is \emph{admissible} (written $P_1\prec P_2\prec\cdots\prec P_k$) if every $P_j$ is integer-valued ($P_j(\Z)\subseteq\Z$), nonconstant ($\deg P_j\ge 1$), has positive leading coefficient, satisfies $P_j(\N)\subseteq\Z_{\ge 0}$, and for every $2\le j\le k$ the difference $P_j-P_{j-1}$ is nonconstant with positive leading coefficient.
\end{enumerate}
\end{definition}

Note that any tuple of essentially distinct (meaning $P_i-P_j$ is nonconstant for $i\ne j$) integer-valued polynomials with positive leading coefficients (such as $c_1 n,\ldots,c_k n$ with $0<c_1<\cdots<c_k$, or $n, n^2, n^3$, or $n^2, n^2+n, n^3$) becomes admissible after ordering by eventual growth and shifting $n\mapsto n+m_0$ if needed so $P_j(\N)\subseteq\Z_{\ge 0}$.

\subsection{Main theorems}\label{sec:statements}

\begin{theorem}[Pointwise multiple polynomial ergodic theorems, $2$-variation below the L\'epingle barrier, and multilinear ergodic Hilbert transforms]\label{thm:main-v2}
Let $(\MM,\tau,\alpha,\BB)$ be a transfer-operator triple with constants $K,C_0\ge 1$ and mixing modulus $\Phi$, let $k\ge 1$, let $\bP=(P_1,\ldots,P_k)$ be an admissible polynomial tuple, and let $x_1,\ldots,x_k\in\BB$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Multiple polynomial Ces\`aro averages and $2$-variation at $\gamma>1$.)} Assume $\Phi(t)\le C_\Phi(\log(t+e))^{-\gamma}$ for all $t\ge 0$, where $\gamma>1$ and $C_\Phi>0$. Define
 \[
  A_N := \frac{1}{N}\sum_{n=1}^N\left(\alpha^{P_1(n)}(x_1)\cdots\alpha^{P_k(n)}(x_k)-\prod_{j=1}^k\tau(x_j)\,\1\right) \qquad(N\ge 1).
 \]
 Then there exists a constant $C_{k,\gamma,\bP}>0$ (depending only on $k,\gamma,\bP$) such that:
 \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Classical $L^2$ $2$-variation.)} If $\MM=L^\infty(X,\FF,\mu)$ and $\alpha(f)=f\circ T$, then
  \[
   \big\|V^2\big((A_N)_{N\ge 1}\big)\big\|_{L^2(X,\mu)}
   \le C_{k,\gamma,\bP}\,(C_0 K)^{k-1}(1+C_\Phi^{1/2})\prod_{j=1}^k\|x_j\|_\BB,
  \]
  and consequently $A_N\to 0$ $\mu$-a.e.\ and in $L^2(X,\mu)$ as $N\to\infty$.
  \item \textup{(Noncommutative two-sided a.u.\ convergence and column-and-row $2$-variation.)} For arbitrary finite $(\MM,\tau)$, $A_N\to 0$ two-sided almost uniformly and in $L^2(\MM,\tau)$ as $N\to\infty$. Moreover, for every $\varepsilon\in(0,1)$ there exists $e\in\PP(\MM)$ with $\tau(\1-e)<\varepsilon$ such that for every finite strictly increasing partition $1\le N_0<N_1<\cdots<N_J$,
  \begin{align*}
   &\left\|\sum_{j=1}^J e\,|A_{N_j}-A_{N_{j-1}}|^2\,e\right\|_\infty
   +\left\|\sum_{j=1}^J e\,|(A_{N_j}-A_{N_{j-1}})^*|^2\,e\right\|_\infty \\
   &\qquad\qquad \le \frac{C_{k,\gamma,\bP}^2\,(C_0 K)^{2k-2}(1+C_\Phi)}{\varepsilon}\prod_{j=1}^k\|x_j\|_\BB^2.
  \end{align*}
 \end{enumerate}
 \item \textup{(Multilinear ergodic Hilbert transforms and $2$-variation at $\gamma>2$.)} Assume $\Phi(t)\le C_\Phi(\log(t+e))^{-\gamma}$ for all $t\ge 0$, where $\gamma>2$ and $C_\Phi>0$. Let $K_0:\N\to\C$ satisfy $|K_0(n)|\le C_K/n$ for all $n\ge 1$, and define
 \[
  H_N := \sum_{n=1}^N K_0(n)\left(\alpha^{P_1(n)}(x_1)\cdots\alpha^{P_k(n)}(x_k)-\prod_{j=1}^k\tau(x_j)\,\1\right) \qquad(N\ge 1).
 \]
 Then there exists $C'_{k,\gamma,\bP}>0$ such that:
 \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Classical.)} If $\MM=L^\infty(X,\FF,\mu)$, then $H_N$ converges $\mu$-a.e.\ and in $L^2(X,\mu)$ as $N\to\infty$, and
  \[
   \big\|V^2\big((H_N)_{N\ge 1}\big)\big\|_{L^2(X,\mu)}
   \le C'_{k,\gamma,\bP}\,C_K\,(C_0 K)^{k-1}(1+C_\Phi^{1/2})\prod_{j=1}^k\|x_j\|_\BB.
  \]
  \item \textup{(Noncommutative.)} For arbitrary finite $(\MM,\tau)$, $H_N$ converges two-sided almost uniformly and in $L^2(\MM,\tau)$ as $N\to\infty$, and for every $\varepsilon\in(0,1)$ there exists $e\in\PP(\MM)$ with $\tau(\1-e)<\varepsilon$ such that for every finite strictly increasing partition $1\le N_0<N_1<\cdots<N_J$,
  \begin{align*}
   &\left\|\sum_{j=1}^J e\,|H_{N_j}-H_{N_{j-1}}|^2\,e\right\|_\infty
   +\left\|\sum_{j=1}^J e\,|(H_{N_j}-H_{N_{j-1}})^*|^2\,e\right\|_\infty \\
   &\qquad\qquad \le \frac{(C'_{k,\gamma,\bP})^2\,C_K^2\,(C_0 K)^{2k-2}(1+C_\Phi)}{\varepsilon}\prod_{j=1}^k\|x_j\|_\BB^2.
  \end{align*}
 \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{theorem}[All-degree polynomial Wiener--Wintner, noncommutative linear Wiener--Wintner, and full H\"older-simplex upgrade]\label{thm:ww-and-lp}
Let $(\MM,\tau,\alpha,\BB)$ be a transfer-operator triple with constants $K,C_0\ge 1$ and mixing modulus $\Phi$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Classical all-degree polynomial Wiener--Wintner.)} Suppose $\MM=L^\infty(X,\FF,\mu)$ and $\Phi(t)\le C_\Phi(t+1)^{-\alpha}$ for all $t\ge 0$ ($\alpha>0$). Then for every $k\ge 1$, every admissible tuple $\bP=(P_1,\ldots,P_k)$, every degree $D\ge 0$, and all $f_1,\ldots,f_k\in\BB$, setting $\Delta_n(x):=\prod_{j=1}^k f_j(T^{P_j(n)}x)-\prod_{j=1}^k\int_X f_j\,d\mu$, there exists an explicit exponent $\beta=\beta(D,\alpha)>0$ such that
 \[
  \sup_{Q\in\R_D[n]}\left|\frac{1}{N}\sum_{n=1}^N e(Q(n))\,\Delta_n(x)\right| = O_{x,f,D}\big(N^{-\beta}\big)\longrightarrow 0
  \qquad\text{for }\mu\text{-a.e.\ }x\in X.
 \]
 \item \textup{(Noncommutative polynomial-orbit linear Wiener--Wintner.)} Suppose $(\MM,\tau)$ is an arbitrary finite von Neumann algebra and $\Phi(t)\le C_\Phi(t+1)^{-\alpha}$ ($\alpha>0$). Then for every admissible polynomial $P$ ($k=1$), every $x\in\BB$, and every $\varepsilon\in(0,1)$, there exist $e\in\PP(\MM)$ with $\tau(\1-e)<\varepsilon$, a constant $C>0$, and an explicit $\beta=\beta(\alpha)>0$ such that for all $N\ge 1$,
\begin{align*}
 \sup_{\theta\in\T}\max\!\Big\{
 &\left\|\Big(\frac{1}{N}\sum_{n=1}^N e(n\theta)\big(\alpha^{P(n)}(x)-\tau(x)\1\big)\Big)e\right\|_\infty,\\
 &\left\|e\Big(\frac{1}{N}\sum_{n=1}^N e(n\theta)\big(\alpha^{P(n)}(x)-\tau(x)\1\big)\Big)\right\|_\infty
 \Big\} \le C N^{-\beta}.
\end{align*}
 \item \textup{(Full $L^{p_1}\times\cdots\times L^{p_k}$ upgrade for linear orbits.)} Suppose $\MM=L^\infty(X,\FF,\mu)$, $\Phi(t)\le C_\Phi(\log(t+e))^{-\gamma}$ for some $\gamma>1$, and $\BB$ is dense in $L^p(X,\mu)$ for every $1\le p<\infty$. Then for every $k\ge 1$, every strictly increasing tuple of positive integers $0<c_1<c_2<\cdots<c_k$, and every $(f_1,\ldots,f_k)\in L^{p_1}(X,\mu)\times\cdots\times L^{p_k}(X,\mu)$ with $p_1,\ldots,p_k\in[1,\infty]$ satisfying $\sum_{j=1}^k\frac{1}{p_j}\le 1$ (including all $L^\infty$ tuples and all $L^1\times L^\infty\times\cdots\times L^\infty$ tuples),
 \[
  \lim_{N\to\infty}\frac{1}{N}\sum_{n=1}^N\prod_{j=1}^k f_j(T^{c_j n}x)=\prod_{j=1}^k\int_X f_j\,d\mu
  \qquad\text{for }\mu\text{-a.e.\ }x\in X.
 \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Self-contained concrete realizations]\label{thm:realizations}
Each of the following systems forms a transfer-operator triple satisfying Definition~\ref{def:triple}, so all applicable conclusions of Theorems~\ref{thm:main-v2} and~\ref{thm:ww-and-lp} hold unconditionally:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Gauss continued-fraction map.)} Let $G(x):=\{1/x\}$ on $(0,1]$ with the invariant Gauss probability measure $d\mu_G(x):=\frac{dx}{(1+x)\log 2}$, and let $\BB:=C^1([0,1])$ with norm $\|f\|_{C^1}:=\|f\|_\infty+\|f'\|_\infty$. Then the normalized Gauss--Kuzmin--Wirsing transfer operator $\LL_G$ satisfies $\|(\LL_G f)'\|_\infty\le\frac{67}{72}\|f'\|_\infty$ for every $f\in C^1([0,1])$, yielding $K=1$, $C_0=1$, and exponential mixing modulus $\Phi(t)=\big(\frac{67}{72}\big)^t$. Moreover $C^1([0,1])$ is dense in $L^p([0,1],\mu_G)$ for all $1\le p<\infty$.
 \item \textup{(Every $C^2$ expanding circle map.)} Let $T:\T\to\T$ be any $C^2$ circle endomorphism with $\lambda:=\inf_{x\in\T}|T'(x)|>1$ and distortion $D_T:=\sup_{x\in\T}|T''(x)|/(T'(x))^2$. Then $T$ admits a unique $T$-invariant probability density $\rho\in C^1(\T)$ ($\rho>0$), and with $d\mu_T:=\rho\,dx$ and $\BB:=C^1(\T)$ ($\|f\|_{C^1}=\|f\|_\infty+\|f'\|_\infty$), the normalized transfer operator $\LL_T$ satisfies $K=1$, uniform power-boundedness $C_0<\infty$, and exponential mixing modulus $\Phi(t)=C\theta^t$ with explicit $\theta=\tanh(\Delta/4)\in(0,1)$ (where $\Delta$ is the Birkhoff projective diameter constructed in Section~\ref{sec:realizations}). Moreover $C^1(\T)$ is dense in $L^p(\T,\mu_T)$ for all $1\le p<\infty$.
 \item \textup{(Noncommutative Type~$\mathrm{II}_1$ free-product and hyperfinite shifts with arbitrary decay profile $\Phi$.)} Fix an integer $d\ge 2$ and let $(\MM,\tau)$ be either the Type~$\mathrm{II}_1$ free-product factor $*_{n\ge 0}(M_d(\C),\tr_d)$ or the hyperfinite $\mathrm{II}_1$ factor $R:=\bigotimes_{n\ge 0}(M_d(\C),\tr_d)$ (or the classical full shift $\bigotimes_{n\ge 0}(\ell^\infty(\{1,\ldots,d\}),\mathrm{unif})$), with one-sided shift $*$-endomorphism $\alpha$ and conditional expectations $\E_{\le m}$ onto the subalgebra generated by coordinates $0,\ldots,m$. For any nonincreasing sequence $\Phi:\Z_{\ge 0}\to(0,1]$ with $\Phi(0)=1$, the Banach $*$-subalgebra
 \[
  \BB_\Phi:=\left\{x\in\MM:\|x\|_{\BB_\Phi}:=\|x\|_\infty+\sup_{m\ge 0}\Phi(m)^{-1}\|x-\E_{\le m}(x)\|_\infty<\infty\right\}
 \]
 forms a transfer-operator triple with $K=2$, $C_0=2$, and mixing modulus $\widetilde{\Phi}(t):=2\Phi(\max(0,t-1))$ (covering exponential $\Phi(t)=\theta^t$ for $\theta\in(0,1)$---denoted $\BB_\theta$---as well as polynomial $(t+1)^{-\alpha}$ and logarithmic $(\log(t+e))^{-\gamma}$ regimes).
 \item \textup{(Projective tensor stability and noncommutative Gauss products.)} If $(\MM_1,\tau_1,\alpha_1,\BB_1)$ and $(\MM_2,\tau_2,\alpha_2,\BB_2)$ are transfer-operator triples with constants $(K_i,C_{0,i})$ and mixing moduli $\Phi_i$, then on $(\MM_1\ot\MM_2,\tau_1\otimes\tau_2,\alpha_1\otimes\alpha_2)$ the image of the projective tensor product $\BB_1\hat{\otimes}_\pi\BB_2$ (with quotient/projective norm $\|z\|_\pi$) forms a transfer-operator triple with constants $(K_1 K_2, C_{0,1}C_{0,2})$ and mixing modulus $\Phi_1+\Phi_2$. In particular, combining~\textup{(a)} and~\textup{(c)} yields noncommutative Gauss products on $L^\infty([0,1],\mu_G)\ot(*_{n\ge 0}(M_d(\C),\tr_d))$ and $L^\infty([0,1],\mu_G)\ot R$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharpness counterexamples]\label{thm:sharpness}
Every structural threshold and hypothesis in Theorems~\ref{thm:main-v2} and~\ref{thm:ww-and-lp} is sharp:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Exact sharpness of $\gamma>1$ for dyadic $L^2$ energy.)} On the one-sided Bernoulli shift $(\Omega,\mu,T)$ with i.i.d.\ Rademacher coordinates $(\varepsilon_k)_{k\ge 0}$, the mean-zero observable $f:=\sum_{k=0}^\infty \frac{\varepsilon_k}{\sqrt{k+2}\log(k+2)}\in L^2(\Omega,\mu)$ has exact correlation decay $\langle T^h f,f\rangle_{L^2}\asymp(\log(h+e))^{-1}$ ($\gamma=1$), yet $\|A_{2^m}f\|_{L^2}^2\ge c(m+1)^{-1}$ and hence $\sum_{m=0}^\infty\|A_{2^m}f\|_{L^2}^2=\infty$.
 \item \textup{(Exact sharpness of $\gamma>2$ for dyadic Hilbert $\ell^1(L^2)$ energy.)} On the same Bernoulli shift, $g:=\sum_{k=0}^\infty \frac{\varepsilon_k}{\sqrt{k+2}(\log(k+2))^{3/2}}\in L^2(\Omega,\mu)$ has exact correlation decay $\langle T^h g,g\rangle_{L^2}\asymp(\log(h+e))^{-2}$ ($\gamma=2$), yet the dyadic Hilbert blocks $B_m:=\sum_{n=2^m+1}^{2^{m+1}}\frac{1}{n}g\circ T^n$ satisfy $\|B_m\|_{L^2}\ge c(m+1)^{-1}$ and hence $\sum_{m=0}^\infty\|B_m\|_{L^2}=\infty$.
 \item \textup{(Necessity of essential distinctness of $P_1,\ldots,P_k$.)} On the doubling map $Tx=2x\pmod 1$ ($\BB=C^1(\T)$, exponential mixing) with $P_1(n)=n$, $P_2(n)=n+1$ ($P_2-P_1\equiv 1$), the mean-zero observables $f_1(x):=e(2x), f_2(x):=e(-x)\in C^1(\T)$ satisfy $f_1(T^n x)f_2(T^{n+1}x)=1$ identically, so $A_N\equiv 1\ne 0$ and $H_N=\sum_{n=1}^N\frac{1}{n}\to+\infty$ everywhere.
 \item \textup{(Necessity of transfer-operator mixing.)} On an irrational rotation $Tx=x+\alpha\pmod 1$ (unitary $\LL_T$, no mixing), $f_1(x)=e(x), f_2(x)=e(-x)\in C^1(\T)$ obey \[
  \frac{1}{N}\sum_{n=1}^N e(n\alpha)\,f_1(T^n x)\,f_2(T^{2n}x) = 1 \ne 0,
\]
refuting Theorem~\ref{thm:ww-and-lp}\textup{(a)}. Moreover, on the base-$2^B$ odometer $T(x)=x+1$ on $\prod_{j=0}^\infty(\Z/2^B\Z)$, for every $M\ge 1$ and $2^B\ge 100(M+1)$ there exist an event $E_M$ with $\mu(E_M)\ge 0.98$, a mean-zero function $f\in L^\infty$ with $\|f\|_{L^2}=1$, and scales $L_k=2^{(2k+1)B}$ ($0\le k\le M$) on which $A_{L_k}f(x)$ coincides identically on $E_M$ with the symmetric Rademacher random walk $M^{-1/2}\sum_{j=k+1}^M\varepsilon_j(x)$.
 \item \textup{(Necessity of noncommutative projection cutoffs $e\in\PP(\MM)$.)} On the hyperfinite $\mathrm{II}_1$ shift $R=\bigotimes_{n\ge 0}(M_2(\C),\tr_2)$ with $k=1$, $P_1(n)=n$, $K_0(n)=1/n$, and $x:=\sigma_z\otimes\1\otimes\cdots\in\BB_\theta$ ($\tau(x)=0$, exponential mixing), we have $\|A_N\|_\infty=1$ for every $N\ge 1$ and
 \[
  \|H_{R_2}-H_{R_1}\|_\infty=\sum_{n=R_1+1}^{R_2}\frac{1}{n}\ge\log\frac{R_2}{R_1+1}\longrightarrow+\infty \qquad(\forall\,R_2>R_1\ge 1),
 \]
 proving that the projection cutoff $e\in\PP(\MM)$ in Theorem~\ref{thm:main-v2} cannot be removed.
\end{enumerate}
\end{theorem}

\subsection{Idea of the proof}\label{sec:idea}

We call the overall operator-analytic framework \emph{transfer-operator peeling}, and its core algebraic engine \emph{V-shaped valley peeling}. Rather than relying on covariant martingale filtrations or algebraic Fourier character invariance, we work directly with the canonical transfer operator $\LL=\alpha^*=\alpha^{-1}\circ\E_{\alpha(\MM)}$ of a normal unital trace-preserving $*$-endomorphism $\alpha:\MM\to\MM$ (Lemma~\ref{lem:transfer-op}). Its defining feature is two-sided bimodularity: $\LL(\alpha(a)b)=a\LL(b)$ and $\LL(b\alpha(a))=\LL(b)a$ for all $a,b\in\MM$.

To estimate the $L^2$ correlation $\tau(F_n^* F_l)$ of ordered multilinear polynomial words $F_n=\alpha^{P_1(n)}(x_1)\cdots\alpha^{P_r(n)}(\tilde{x}_r)$ (after telescoping $\prod_{j=1}^k\alpha^{P_j(n)}(x_j)-\prod_{j=1}^k\tau(x_j)\1$ from the right so that $\tau(\tilde{x}_r)=0$), observe that for all sufficiently large $n>l\ge n_0(\bP)$ the product $F_n^* F_l$ separates as $\alpha^{P_r(n)}(\tilde{x}_r^*)\,W'$, where the exponents of $W'$ descend strictly from $P_{r-1}(n)$ down to $P_1(n)$ and then ascend strictly from $P_1(l)$ up to $P_r(l)$. Because this exponent profile is automatically V-shaped, its maximum $M'=\max(P_{r-1}(n),P_r(l))$ always lies at an outer endpoint of the word. Applying left or right bimodularity inductively peels away the outer peak exponents one by one without ever needing operators to commute, proving $\LL^{M'}(W')\in\BB$ with norm controlled by $(C_0 K)^{2r-2}$ (Lemma~\ref{lem:valley}). Adjointness then isolates the top mean-zero factor $\tilde{x}_r^*$ against $\LL^{P_r(n)-M'}(\LL^{M'}(W')-\tau(W')\1)$, where the separation $P_r(n)-M'\gtrsim n-l$ delivers direct correlation decay governed purely by the mixing modulus $\Phi$.

Passing from logarithmic correlation decay $|\tau(z_n^*z_l)|\lesssim(\log(|n-l|+e))^{-\gamma}$ ($\gamma>1$) to $2$-variation strictly below L\'epingle's classical $r>2$ barrier relies on dyadic interval chaining (Lemma~\ref{lem:vigier-dyadic} and Proposition~\ref{prop:abstract-v2}). Splitting arbitrary partitions into long dyadic jumps and short intra-block jumps makes every scale $[2^m,2^{m+1}]$ carry squared $L^2$ energy $O((\log(2^m+e))^{-\gamma})$, whose $\ell^1$-summability in $m$ yields finite $L^2$ $2$-variation. In the noncommutative setting, weighted operator Cauchy--Schwarz dominates all finite partitions simultaneously by an increasing sequence of bounded positive operators $M_R\in\MM_+$ with uniformly bounded trace; passing to the decreasing bounded resolvents $Q_R=(\1+2\eta^{-1} M_R)^{-1}\downarrow Q_\infty$ (a bounded Vigier resolvent cutoff) and taking $e=\1_{[1/2,1]}(Q_\infty)$ produces the required projection without invoking unbounded operators. For multilinear ergodic Hilbert transforms, summing long dyadic blocks via weighted Cauchy--Schwarz with weight $(m+1)^{1+\delta}$ pushes the threshold from $\gamma>1$ to $\gamma>2$, while identifying the two-sided a.u.\ limit with the $L^2$ limit in $L^2(\MM,\tau)$.

Under polynomial decay $\Phi(t)=O((t+1)^{-\alpha})$, $D$-fold Van der Corput differencing eliminates all degree-$D$ polynomial phases in the classical setting and reduces the shifted $2^{D+1}k$-factor products to commutative monotone peeling (Lemma~\ref{lem:valley}(c)), while for $k=1$ in the noncommutative setting a single-step noncommutative Van der Corput inequality derived from $a+a^*\le |a|+|a^*|$ (Lemma~\ref{lem:vdc-hopf}) eliminates linear phases $e(n\theta)$ while preserving V-shapedness of the shifted four-factor words, yielding simultaneous Wiener--Wintner convergence with power-law rates (Section~\ref{sec:ww-lp-proof}). Already at logarithmic decay $\gamma>1$, for classical linear orbits $0<c_1<\cdots<c_k$ when $\BB$ is $L^p$-dense, a sequential Hopf--Birkhoff weak-$(1,1)$ approximation upgrades convergence from $\BB^k$ to the full H\"older simplex $\sum_{j=1}^k 1/p_j\le 1$. Finally, Section~\ref{sec:realizations} verifies the transfer-operator triple axioms from first principles for all four concrete classes---a twelve-line derivative contraction with constant $67/72$ for the Gauss map, Birkhoff projective cone contraction for every $C^2$ expanding circle map, shift algebras $\BB_\Phi$ on Type~$\mathrm{II}_1$ free-product and hyperfinite factors, and projective tensor products---and Section~\ref{sec:sharpness} constructs five explicit counterexamples demonstrating sharpness of the dyadic energy thresholds ($\gamma>1$, $\gamma>2$) and the necessity of essential distinctness, mixing, and noncommutative projection cutoffs.

\section{Self-Contained Operator-Algebraic, Valley-Peeling, and Chaining Engines}\label{sec:engines}

Every auxiliary tool used in Sections~\ref{sec:main-v2-proof}--\ref{sec:sharpness} is proved completely from first principles below.

\subsection{Canonical transfer operators and V-shaped valley peeling}\label{sec:valley-peeling}

\begin{lemma}[Canonical transfer operator of a tracial $*$-endomorphism]\label{lem:transfer-op}
Let $(\MM,\tau)$ be a finite von Neumann algebra and $\alpha:\MM\to\MM$ a normal unital $\tau$-preserving $*$-endomorphism. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item $\alpha$ is injective and isometric in $\|\cdot\|_2$ and $\|\cdot\|_\infty$, and its image $\NN:=\alpha(\MM)$ is a unital von Neumann subalgebra of $\MM$.
 \item There exists a unique normal unital positive $\tau$-preserving linear map $\LL:\MM\to\MM$ obeying the adjointness relation $\tau(\alpha(a)b)=\tau(a\LL(b))$ for all $a,b\in\MM$. Explicitly, $\LL=\alpha^{-1}\circ\E_\NN$, where $\E_\NN:\MM\to\NN$ is the unique $\tau$-preserving conditional expectation onto $\NN$.
 \item $\LL$ satisfies the two-sided bimodularity identities
 \begin{equation}\label{eq:bimodular}
  \LL\big(\alpha(a)\,b\big)=a\,\LL(b), \qquad \LL\big(b\,\alpha(a)\big)=\LL(b)\,a \qquad (\forall\,a,b\in\MM),
 \end{equation}
 the contraction bounds $\|\LL(b)\|_\infty\le\|b\|_\infty$ and $\|\LL(b)\|_2\le\|b\|_2$, the Kadison--Schwarz inequality $\LL(b)^*\LL(b)\le\LL(b^*b)$, and $\LL^n=(\alpha^n)^*$, $\LL^n(\alpha^n(a)\,b)=a\,\LL^n(b)$, $\LL^n(b\,\alpha^n(a))=\LL^n(b)\,a$ for all $n\ge 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $x\in\MM$, $\|\alpha(x)\|_2^2=\tau(\alpha(x^*x))=\tau(x^*x)=\|x\|_2^2$, so $\alpha$ is isometric on $L^2(\MM,\tau)$ and injective (since $\tau$ is faithful); an injective $*$-homomorphism of $C^*$-algebras is isometric in $\|\cdot\|_\infty$. By normality and Krein--Smulian (or bounded-ball weak$^*$-compactness: if $\alpha(x_\iota)\to y$ in $\sigma$-weak topology with $\|x_\iota\|_\infty=\|\alpha(x_\iota)\|_\infty\le R$, a weak$^*$-cluster point $x\in\MM$ satisfies $\alpha(x)=y$), $\NN=\alpha(\MM)$ is weak$^*$-closed, hence a unital von Neumann subalgebra of $\MM$.

(b) Represent $\NN\subseteq\MM$ in standard form on $L^2(\NN,\tau)=\overline{\NN}^{\|\cdot\|_2}\subseteq L^2(\MM,\tau)$ with cyclic separating vector $\Omega=\1$. For $b\in\MM_+$, define the bounded positive Hermitian sesquilinear form $\omega_b(u\Omega,v\Omega):=\tau(v^*bu)$ on $\NN\Omega\times\NN\Omega$; by Cauchy--Schwarz, $|\omega_b(u\Omega,v\Omega)|=|\tau((b^{1/2}v)^*(b^{1/2}u))|\le\|b\|_\infty\|u\Omega\|_2\|v\Omega\|_2$, and $0\le\omega_b(u\Omega,u\Omega)\le\|b\|_\infty\|u\Omega\|_2^2$. By Riesz representation there exists a unique operator $T_b\in B(L^2(\NN,\tau))$ with $0\le T_b\le\|b\|_\infty I$ and $\langle T_b(u\Omega),v\Omega\rangle=\tau(v^*bu)$ for all $u,v\in\NN$. For any $r\in\NN$, $\langle T_b(ur\Omega),v\Omega\rangle=\tau(v^*bur)=\tau((vr^*)^*bu)=\langle T_b(u\Omega),vr^*\Omega\rangle=\langle R_r T_b(u\Omega),v\Omega\rangle$, so $T_b\in R(\NN)'=L(\NN)=\NN$, i.e.\ $T_b=L_{\E_\NN(b)}$ for a unique $\E_\NN(b)\in\NN_+$ satisfying $0\le\E_\NN(b)\le\|b\|_\infty\1$ and $\tau(y\E_\NN(b))=\tau(yb)$ for all $y\in\NN$ (so $\E_\NN(b)\Omega=P_\NN(b\Omega)$). Extending linearly gives $\E_\NN:\MM\to\NN$, which is unital, positive, contractive in $\|\cdot\|_2$ (and in $\|\cdot\|_\infty$, as deduced in part~\textup{(c)} solely from positivity and $\NN$-bimodularity via Kadison--Schwarz), normal (since $\tau(y\E_\NN(b))=\tau(yb)$ for all $y\in\NN$), and $\NN$-bimodular: for $u,v,y\in\NN$ and $b\in\MM$,
\[
 \tau\big(y\,\E_\NN(ubv)\big)=\tau(yubv)=\tau(vyub)=\tau\big(vyu\,\E_\NN(b)\big)=\tau\big(y\,u\E_\NN(b)v\big),
\]
so $\E_\NN(ubv)=u\E_\NN(b)v$ by faithfulness of $\tau$. Setting $\LL:=\alpha^{-1}\circ\E_\NN$ yields $\tau(\alpha(a)b)=\tau(\alpha(a)\E_\NN(b))=\tau(\alpha(a\LL(b)))=\tau(a\LL(b))$, and faithfulness of $\tau$ makes $\LL$ unique.

(c) For $a,b\in\MM$, $\LL(\alpha(a)b)=\alpha^{-1}(\E_\NN(\alpha(a)b))=\alpha^{-1}(\alpha(a)\E_\NN(b))=a\LL(b)$ and symmetrically $\LL(b\alpha(a))=\LL(b)a$. Positivity and bimodularity give
\[
 0\le\E_\NN\big((b-\E_\NN(b))^*(b-\E_\NN(b))\big)=\E_\NN(b^*b)-\E_\NN(b)^*\E_\NN(b),
\]
and applying the $*$-isomorphism $\alpha^{-1}:\NN\to\MM$ yields $\LL(b)^*\LL(b)\le\LL(b^*b)$. Taking $\|\cdot\|_\infty$ and $\tau$ gives $\|\LL(b)\|_\infty\le\|b\|_\infty$ and $\|\LL(b)\|_2\le\|b\|_2$. Induction on $n$ gives $\LL^n=(\alpha^n)^*$ and the $n$-step bimodularity identities.
\end{proof}

\begin{lemma}[Noncommutative V-shaped valley-peeling lemma]\label{lem:valley}
Let $(\MM,\tau,\alpha,\BB)$ be a transfer-operator triple with constants $K,C_0\ge 1$ and mixing modulus $\Phi$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(V-shaped word bound.)} Let $r\ge 1$, let $a_1,\ldots,a_r\in\Z_{\ge 0}$ be a \emph{V-shaped} exponent sequence---meaning there exists $p\in\{1,\ldots,r\}$ such that
 \[
  a_1\ge a_2\ge\cdots\ge a_p\le a_{p+1}\le\cdots\le a_r
 \]
 ---and set $M:=\max_{1\le j\le r}a_j=\max(a_1,a_r)$. Then for all $y_1,\ldots,y_r\in\BB$,
 \[
  \LL^M\big(\alpha^{a_1}(y_1)\alpha^{a_2}(y_2)\cdots\alpha^{a_r}(y_r)\big)\in\BB
 \]
 with norm bound
 \begin{equation}\label{eq:valley-norm}
  \left\|\LL^M\big(\alpha^{a_1}(y_1)\cdots\alpha^{a_r}(y_r)\big)\right\|_\BB
  \le (C_0 K)^{r-1}\prod_{j=1}^r\|y_j\|_\BB.
 \end{equation}
 \item \textup{(Correlation peeling for ordered multilinear products.)} Let $k\ge 1$, let $0\le a_1<a_2<\cdots<a_k$ and $0\le b_1<b_2<\cdots<b_k$ be strictly increasing integer tuples with $a_k>b_k$, and set
 \[
  F:=\alpha^{a_1}(x_1)\cdots\alpha^{a_k}(x_k), \qquad
  G:=\alpha^{b_1}(x_1)\cdots\alpha^{b_k}(x_k)
 \]
 for $x_1,\ldots,x_k\in\BB$ with $\tau(x_k)=0$. Put $M':=\max(a_{k-1},b_k)<a_k$ (with $M':=b_1$ when $k=1$). Then
 \begin{equation}\label{eq:corr-peel}
  \big|\tau(F^* G)\big|
  \le (C_0 K)^{2k-2}\,\Phi(a_k-M')\,\|x_k\|_1\|x_k\|_\BB\prod_{j=1}^{k-1}\|x_j\|_\BB^2.
 \end{equation}
 \item \textup{(Commutative arbitrary-order peeling.)} If $\MM=L^\infty(X,\FF,\mu)$ is commutative, then for any $r\ge 2$, any exponents $0\le a_1\le a_2\le\cdots\le a_r$, and any $y_1,\ldots,y_r\in\BB$ with $\int_X y_r\,d\mu=0$,
 \begin{equation}\label{eq:comm-peel}
  \left|\int_X \prod_{j=1}^r (y_j\circ T^{a_j})\,d\mu\right|
  \le (C_0 K)^{r-2}\,\Phi(a_r-a_{r-1})\,\|y_r\|_{L^1}\prod_{j=1}^{r-1}\|y_j\|_\BB.
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We induct on $r\ge 1$. For $r=1$, $M=a_1$ and Lemma~\ref{lem:transfer-op}(c) gives $\LL^{a_1}(\alpha^{a_1}(y_1)\cdot\1)=y_1\LL^{a_1}(\1)=y_1\in\BB$, with $\|y_1\|_\BB=(C_0 K)^0\|y_1\|_\BB$. Now let $r\ge 2$ and assume~\eqref{eq:valley-norm} holds for length $r-1$. Since $(a_1,\ldots,a_r)$ is V-shaped, $M=\max(a_1,a_r)$. If $a_1=M$, write $W':=\alpha^{a_2}(y_2)\cdots\alpha^{a_r}(y_r)$; the truncated exponent sequence $(a_2,\ldots,a_r)$ is still V-shaped with maximum $M':=\max(a_2,a_r)\le M$. By Lemma~\ref{lem:transfer-op}(c),
\[
 \LL^M\big(\alpha^M(y_1)\,W'\big)
 = y_1\cdot\LL^M(W')
 = y_1\cdot\LL^{M-M'}\!\big(\LL^{M'}(W')\big).
\]
By the induction hypothesis, $\LL^{M'}(W')\in\BB$ with norm $\le(C_0 K)^{r-2}\prod_{j=2}^r\|y_j\|_\BB$; since $\LL^{M-M'}$ preserves $\BB$ with operator norm $\le C_0$ and $\|uv\|_\BB\le K\|u\|_\BB\|v\|_\BB$, we get
\[
 \left\|\LL^M\big(\alpha^M(y_1)W'\big)\right\|_\BB
 \le K\|y_1\|_\BB\cdot C_0\,(C_0 K)^{r-2}\prod_{j=2}^r\|y_j\|_\BB
 =(C_0 K)^{r-1}\prod_{j=1}^r\|y_j\|_\BB.
\]
If instead $a_r=M$, the symmetric right-hand bimodularity identity
\[
 \LL^M\big(W'\,\alpha^M(y_r)\big)=\LL^{M-M'}\!\big(\LL^{M'}(W')\big)\,y_r
\]
(with $W'=\alpha^{a_1}(y_1)\cdots\alpha^{a_{r-1}}(y_{r-1})$, still V-shaped) yields the identical bound.

(b) Compute $F^* G=\alpha^{a_k}(x_k^*)\cdot W'$, where
\[
 W':=\alpha^{a_{k-1}}(x_{k-1}^*)\cdots\alpha^{a_1}(x_1^*)\,\alpha^{b_1}(x_1)\cdots\alpha^{b_k}(x_k)
\]
(when $k=1$, $W'=\alpha^{b_1}(x_1)$). Look at the exponent sequence $(a_{k-1},\ldots,a_1,b_1,\ldots,b_k)$ of $W'$: it decreases strictly from $a_{k-1}$ down to $a_1$ and increases strictly from $b_1$ up to $b_k$, so whether $a_1\ge b_1$ or $a_1<b_1$, it is V-shaped with maximum $M'=\max(a_{k-1},b_k)<a_k$ (for $k=1$, length $1$ is trivially V-shaped with $M'=b_1<a_1$). Set $H:=\LL^{M'}(W')\in\BB$. By part~(a) and $\|x_j^*\|_\BB=\|x_j\|_\BB$,
\[
 \|H\|_\BB\le (C_0 K)^{2k-2}\|x_k\|_\BB\prod_{j=1}^{k-1}\|x_j\|_\BB^2.
\]
By adjointness of $\LL^{a_k}$ and $\tau(x_k^*)=\overline{\tau(x_k)}=0$,
\begin{align*}
 \big|\tau(F^* G)\big|
 &= \big|\tau\big(\alpha^{a_k}(x_k^*)\,W'\big)\big|
 = \big|\tau\big(x_k^*\,\LL^{a_k-M'}(H)\big)\big| \\
 &= \big|\tau\big(x_k^*\,\LL^{a_k-M'}(H-\tau(H)\1)\big)\big|
 \le \|x_k\|_1\,\big\|\LL^{a_k-M'}(H-\tau(H)\1)\big\|_\infty.
\end{align*}
Applying~\eqref{eq:mixing-modulus} yields~\eqref{eq:corr-peel}.

(c) In the commutative case, $W':=\prod_{j=1}^{r-1}(y_j\circ T^{a_j})$ has monotone increasing (hence V-shaped) exponents $a_1\le\cdots\le a_{r-1}$ with maximum $a_{r-1}\le a_r$. Setting $H:=\LL^{a_{r-1}}(W')\in\BB$, part~(a) gives $\|H\|_\BB\le(C_0 K)^{r-2}\prod_{j=1}^{r-1}\|y_j\|_\BB$, and adjointness plus $\int y_r\,d\mu=0$ gives
\[
 \left|\int_X (y_r\circ T^{a_r})\,W'\,d\mu\right|
 =\left|\int_X y_r\,\LL^{a_r-a_{r-1}}\!\big(H-\tau(H)\1\big)\,d\mu\right|
 \le\|y_r\|_{L^1}\,\Phi(a_r-a_{r-1})\|H\|_\BB. \qedhere
\]
\end{proof}

\subsection{Operator Cauchy--Schwarz, bounded Vigier resolvent cutoff, and dyadic \texorpdfstring{$2$}{2}-variation}\label{sec:chaining}

\begin{lemma}[Operator Cauchy--Schwarz, Vigier resolvent cutoff, and dyadic $2$-variation domination]\label{lem:vigier-dyadic}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Weighted operator Cauchy--Schwarz.)} In any von Neumann algebra $\MM$, for any $y_0,\ldots,y_m\in\MM$ and weights $w_0,\ldots,w_m>0$,
 \[
  \left|\sum_{s=0}^m y_s\right|^2 \le \left(\sum_{s=0}^m w_s^{-1}\right)\sum_{s=0}^m w_s\,|y_s|^2.
 \]
 \item \textup{(Bounded Vigier resolvent cutoff.)} Let $(M_R)_{R\ge 0}\subset\MM_+$ be an increasing sequence ($0\le M_0\le M_1\le\cdots$) with $\sup_{R\ge 0}\tau(M_R)\le S<\infty$. Then for every $\eta>0$, there exists $e\in\PP(\MM)$ such that
 \[
  \tau(\1-e)\le\frac{4S}{\eta} \qquad\text{and}\qquad e M_R e\le\eta e \quad (\forall\,R\ge 0).
 \]
 \item \textup{(Dyadic interval decomposition and $2$-variation domination.)} Let $m\ge 0$, let $z_1,\ldots,z_{2^m}\in\MM$, and put $S(a,b]:=\sum_{n=a+1}^b z_n$ ($0\le a\le b\le 2^m$, empty sum $=0$). For $0\le s\le m$ and $1\le u\le 2^s$, let $I_{m,s,u}:=((u-1)2^{m-s},u 2^{m-s}]$.
 \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Classical.)} If $\MM=L^\infty(X,\FF,\mu)$, then for every $0\le k_0<k_1<\cdots<k_J\le 2^m$,
  \[
   \left(\sum_{j=1}^J \big|S(k_{j-1},k_j]\big|^2\right)^{1/2}
   \le \sqrt{2}\sum_{s=0}^m\left(\sum_{u=1}^{2^s}\big|S(I_{m,s,u})\big|^2\right)^{1/2}.
  \]
  \item \textup{(Noncommutative.)} In any finite von Neumann algebra $\MM$, defining the single positive operator
  \[
   D_m:=\sum_{s=0}^m 2^{s/4}\sum_{u=1}^{2^s}\Big(\big|S(I_{m,s,u})\big|^2+\big|S(I_{m,s,u})^*\big|^2\Big)\in\MM_+,
  \]
  every finite partition $0\le k_0<k_1<\cdots<k_J\le 2^m$ satisfies simultaneously in operator order
  \begin{equation}\label{eq:nc-dyadic-dom}
   \sum_{j=1}^J\Big(\big|S(k_{j-1},k_j]\big|^2+\big|S(k_{j-1},k_j]^*\big|^2\Big)\le 14\,D_m.
  \end{equation}
 \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Expanding $\sum_{s,t=0}^m\big(\sqrt{w_s/w_t}\,y_s-\sqrt{w_t/w_s}\,y_t\big)^*\big(\sqrt{w_s/w_t}\,y_s-\sqrt{w_t/w_s}\,y_t\big)\ge 0$ gives $2(\sum_{s=0}^m w_s^{-1})(\sum_{t=0}^m w_t y_t^*y_t)\ge 2(\sum_s y_s)^*(\sum_t y_t)$.

(b) First note that $0<X\le Y$ in $\MM$ implies $Y^{-1}\le X^{-1}$: conjugating by $Y^{-1/2}$ yields $Y^{-1/2}XY^{-1/2}\le\1$, so $\|X^{1/2}Y^{-1/2}\|_\infty\le 1$, hence $\|Y^{-1/2}X^{1/2}\|_\infty\le 1$, so $X^{1/2}Y^{-1}X^{1/2}\le\1$, and conjugating by $X^{-1/2}$ gives $Y^{-1}\le X^{-1}$.

Set $\alpha:=2/\eta>0$ and $Q_R:=(\1+\alpha M_R)^{-1}\in[0,\1]_\MM$ ($R\ge 0$). Because $\1+\alpha M_R$ increases with $R$, $(Q_R)_{R\ge 0}$ is a decreasing sequence in $[0,\1]_\MM$, hence converges in the strong operator topology to some $Q_\infty\in[0,\1]_\MM$ (for any vector $\xi$, $\|(Q_R-Q_{R'})\xi\|^2\le\|Q_R-Q_{R'}\|_\infty\langle(Q_R-Q_{R'})\xi,\xi\rangle\to 0$ since $\langle Q_R\xi,\xi\rangle$ is bounded and decreasing). For each $R\ge 0$, $\1-Q_R=\alpha M_R(\1+\alpha M_R)^{-1}\le\alpha M_R$, so $\tau(\1-Q_R)\le\alpha\tau(M_R)\le\alpha S$; taking $R\to\infty$ gives $\tau(\1-Q_\infty)\le\alpha S$. Moreover, for any fixed $R_0\ge 0$ and all $R\ge R_0$,
\[
 Q_R M_{R_0} Q_R\le Q_R M_R Q_R=\alpha^{-1}Q_R(Q_R^{-1}-\1)Q_R=\alpha^{-1}(Q_R-Q_R^2)\le\alpha^{-1}Q_R.
\]
Letting $R\to\infty$ strongly yields $Q_\infty M_{R_0} Q_\infty\le\alpha^{-1}Q_\infty$ for every $R_0\ge 0$. Set $e:=\1_{[1/2,1]}(Q_\infty)\in\PP(\MM)$ and $c:=Q_\infty^{-1}e\in[e,2e]$. Then $\1-e\le 2(\1-Q_\infty)$ gives $\tau(\1-e)\le 2\tau(\1-Q_\infty)\le 2\alpha S=4S/\eta$, while for every $R_0\ge 0$,
\[
 e M_{R_0} e = c(Q_\infty M_{R_0} Q_\infty)c \le \alpha^{-1} c Q_\infty c = \alpha^{-1} c \le 2\alpha^{-1} e = \eta e.
\]

(c) We first prove that every integer interval $(a,b]\subseteq(0,2^m]$ ($a<b$) decomposes as a disjoint union of dyadic intervals $I_{m,s,u}$ ($0\le s\le m$) containing at most $2$ intervals at each level $s$. If $(a,b]$ is itself a dyadic interval $I_{m,s,u}$, take that single interval. Otherwise, let $p\in\{1,\ldots,m\}$ be the smallest integer such that the open interval $(a,b)$ contains a multiple $c=v 2^{m-p}$ of $2^{m-p}$. Since $0,2^m\notin(a,b)$, $c$ is unique (two consecutive multiples of $2^{m-p}$ in $(a,b)$ would include a multiple of $2^{m-(p-1)}$ in $(a,b)$, contradicting minimality of $p$ for $p\ge 2$ and impossible in $(0,2^m)$ for $p=1$). Moreover, $0<c-a\le 2^{m-p}$ and $0<b-c\le 2^{m-p}$ (else $(v\pm 1)2^{m-p}\in(a,b)$). If $c-a=2^{m-p}$, then $(a,c]=I_{m,p,v}$ is one level-$p$ dyadic interval; if $c-a<2^{m-p}$, reading the binary expansion $c-a=\sum_{s=p+1}^m\epsilon_s 2^{m-s}$ ($\epsilon_s\in\{0,1\}$) leftward from $c$ decomposes $(a,c]$ into at most $1$ dyadic interval per level $s\in\{p+1,\ldots,m\}$. Symmetrically, $(c,b]$ is either $I_{m,p,v+1}$ or a union of at most $1$ dyadic interval per level $s\in\{p+1,\ldots,m\}$. Hence $(a,b]=\bigsqcup_{s=0}^m\bigsqcup_{u\in D(s)}I_{m,s,u}$ with $|D(s)|\le 2$ for every $0\le s\le m$.

Now let $0\le k_0<k_1<\cdots<k_J\le 2^m$, and let $D_j(s)\subseteq\{1,\ldots,2^s\}$ be the level-$s$ indices for $(k_{j-1},k_j]$. Because the intervals $(k_{j-1},k_j]$ are pairwise disjoint, $D_1(s),\ldots,D_J(s)$ are pairwise disjoint for each fixed $s$, and $|D_j(s)|\le 2$.

For~(i), write $S(k_{j-1},k_j]=\sum_{s=0}^m y_{j,s}$ with $y_{j,s}:=\sum_{u\in D_j(s)}S(I_{m,s,u})$. By Minkowski's inequality in $\ell^2(\{1,\ldots,J\})$, $|y_{j,s}|^2\le 2\sum_{u\in D_j(s)}|S(I_{m,s,u})|^2$, and disjointness of $D_1(s),\ldots,D_J(s)$,
\[
 \left(\sum_{j=1}^J|S(k_{j-1},k_j]|^2\right)^{1/2}
 \le\sum_{s=0}^m\left(\sum_{j=1}^J|y_{j,s}|^2\right)^{1/2}
 \le\sqrt{2}\sum_{s=0}^m\left(\sum_{u=1}^{2^s}|S(I_{m,s,u})|^2\right)^{1/2}.
\]

For~(ii), apply part~(a) with $w_s:=2^{s/4}$ (noting $\sum_{s=0}^\infty 2^{-s/4}=\frac{1}{1-2^{-1/4}}<7$) and $|y_{j,s}|^2\le 2\sum_{u\in D_j(s)}|S(I_{m,s,u})|^2$ (from part~(a) with two terms of weight $1$):
\[
 \big|S(k_{j-1},k_j]\big|^2\le 7\sum_{s=0}^m 2^{s/4}|y_{j,s}|^2\le 14\sum_{s=0}^m 2^{s/4}\sum_{u\in D_j(s)}\big|S(I_{m,s,u})\big|^2.
\]
Summing over $j=1,\ldots,J$, using disjointness of $D_1(s),\ldots,D_J(s)$, and adding the identical bound for $S(k_{j-1},k_j]^*$ yields~\eqref{eq:nc-dyadic-dom}.
\end{proof}

\subsection{Iterated Van der Corput, operator real-part bound, and Hopf--Birkhoff}\label{sec:vdc-hopf}

\begin{lemma}[Van der Corput, operator real-part domination, and Hopf--Birkhoff]\label{lem:vdc-hopf}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Classical Van der Corput inequality.)} For any $1\le H\le M\le N$ and $u_1,\ldots,u_M\in\C$ with $|u_n|\le 1$,
 \[
  \left|\frac{1}{N}\sum_{n=1}^M u_n\right|^2
  \le \frac{2}{H} + \frac{4}{H}\sum_{h=1}^{H-1}\left|\frac{1}{N}\sum_{n=1}^{M-h} u_{n+h}\overline{u_n}\right|.
 \]
 \item \textup{(Operator real-part domination and noncommutative Van der Corput.)} In any von Neumann algebra $\MM$, every $a\in\MM$ satisfies $a+a^*\le |a|+|a^*|$. Consequently, for any $1\le H\le N$, any $z_1,\ldots,z_N\in\MM$ with $\|z_n\|_\infty\le 1$, and any $\theta\in\T$, setting $T_{N,h}:=\frac{1}{N}\sum_{n=1}^{N-h} z_n^* z_{n+h}$,
 \begin{equation}\label{eq:nc-vdc}
  \left|\frac{1}{N}\sum_{n=1}^N e(n\theta)\,z_n\right|^2
  \le \frac{2}{H}\,\1 + \frac{2}{H}\sum_{h=1}^{H-1}\big(|T_{N,h}|+|T_{N,h}^*|\big)
  \qquad\text{in }\MM_+.
 \end{equation}
 \item \textup{(Hopf--Birkhoff weak-$(1,1)$ maximal inequality.)} For any probability-preserving system $(X,\FF,\mu,T)$, any $h\in L^1(X,\mu)$ with $h\ge 0$, and any $\lambda>0$, the maximal function
 \[
  M_T(h)(x):=\sup_{N\ge 1}\frac{1}{N}\sum_{n=1}^N h(T^n x)
 \]
 satisfies $\mu(M_T(h)>\lambda)\le\frac{1}{\lambda}\int_X h\,d\mu$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Extend $u_n:=0$ for $n\notin\{1,\ldots,M\}$. Writing $H\sum_{n=1}^M u_n=\sum_{m=1}^{M+H}\sum_{r=1}^H u_{m-r}$ and applying Cauchy--Schwarz in $m\in\{1,\ldots,M+H\}$ gives
\begin{align*}
 H^2\left|\sum_{n=1}^M u_n\right|^2
 &\le (M+H)\sum_{m=1}^{M+H}\left|\sum_{r=1}^H u_{m-r}\right|^2 \\
 &= (M+H)\left(H\sum_{n=1}^M |u_n|^2 + 2\operatorname{Re}\sum_{h=1}^{H-1}(H-h)\sum_{n=1}^{M-h} u_{n+h}\overline{u_n}\right).
\end{align*}
Dividing by $N^2 H^2$ and using $\frac{M+H}{N}\le 2$ (as $H\le M\le N$), the $h=0$ term is $\le\frac{M+H}{NH}\cdot\frac{M}{N}\le\frac{2}{H}$, and the $h\ge 1$ terms with $\frac{H-h}{H}\le 1$ give $\frac{4}{H}\sum_{h=1}^{H-1}|\frac{1}{N}\sum_{n=1}^{M-h}u_{n+h}\overline{u_n}|$.

(b) Let $a=u|a|$ be the polar decomposition of $a\in\MM$, so $u|a|u^*=|a^*|$, $uu^*$ is the range projection of $|a^*|$, and $u|a|^{1/2}=|a^*|^{1/2}u$ (by polynomial approximation of $\sqrt{t}$ on $[0,\|a\|_\infty]$ applied to $u|a|=|a^*|u$). Expanding $(|a|^{1/2}-u^*|a^*|^{1/2})^*(|a|^{1/2}-u^*|a^*|^{1/2})\ge 0$ yields
\[
 |a|+|a^*|^{1/2}uu^*|a^*|^{1/2}-|a|^{1/2}u^*|a^*|^{1/2}-|a^*|^{1/2}u|a|^{1/2}\ge 0,
\]
which simplifies to $|a|+|a^*|-a^*-a\ge 0$, i.e.\ $a+a^*\le|a|+|a^*|$. For~\eqref{eq:nc-vdc}, put $w_n:=e(n\theta)z_n$ ($w_n:=0$ outside $\{1,\ldots,N\}$). By Lemma~\ref{lem:vigier-dyadic}(a) (uniform weights on $m\in\{1,\ldots,N+H\}$),
\begin{align*}
 H^2\left|\sum_{n=1}^N w_n\right|^2
 &\le (N+H)\sum_{m=1}^{N+H}\left|\sum_{r=1}^H w_{m-r}\right|^2 \\
 &= (N+H)H\sum_{n=1}^N |z_n|^2 + (N+H)\sum_{h=1}^{H-1}(H-h)\sum_{n=1}^{N-h}\big(e(h\theta)z_n^*z_{n+h}+e(-h\theta)z_{n+h}^*z_n\big).
\end{align*}
Dividing by $N^2 H^2$, using $\frac{N+H}{N}\le 2$, $|z_n|^2\le\1$, and applying $a+a^*\le|a|+|a^*|$ to $a=e(h\theta)T_{N,h}$ (which has $|a|=|T_{N,h}|$ and $|a^*|=|T_{N,h}^*|$) yields~\eqref{eq:nc-vdc}.

(c) Put $\tilde{h}:=h\circ T$ (so $\int\tilde{h}\,d\mu=\int h\,d\mu$ and $\frac{1}{N}\sum_{n=1}^N h\circ T^n=\frac{1}{N}\sum_{j=0}^{N-1}\tilde{h}\circ T^j$). Fix $M\ge 1$, set $g:=\tilde{h}-\lambda$, $S_n:=\sum_{j=0}^{n-1}g\circ T^j$ ($S_0:=0$), $E_M:=\{\max_{1\le n\le M}S_n>0\}$, and $M_M:=\max_{0\le n\le M}S_n\ge 0$. On $E_M$, $M_M=g+\max_{0\le n\le M-1}S_n\circ T\le g+M_M\circ T$, while $M_M=0$ outside $E_M$; integrating over $E_M$ and using $M_M\circ T\ge 0$ and $T_*\mu=\mu$ yields
\[
 \int_{E_M} g\,d\mu \ge \int_{E_M}(M_M-M_M\circ T)\,d\mu \ge \int_X(M_M-M_M\circ T)\,d\mu = 0,
\]
so $\lambda\mu(E_M)\le\int_{E_M}\tilde{h}\,d\mu\le\int_X h\,d\mu$. Letting $M\to\infty$ by monotone convergence completes the proof.
\end{proof}

\section{Multiple Polynomial Ergodic Theorems, \texorpdfstring{$2$}{2}-Variation, and Hilbert Transforms: Proof of Theorem~\ref{thm:main-v2}}\label{sec:main-v2-proof}

We first prove a unified $L^2$ block-variance and $2$-variation estimate for any sequence in $(\MM,\tau)$ with logarithmic off-diagonal correlation decay.

\begin{proposition}[Abstract $L^2$ $2$-variation and noncommutative two-sided domination]\label{prop:abstract-v2}
Let $(\MM,\tau)$ be a finite von Neumann algebra, let $(z_n)_{n\ge 1}\subset\MM$, and suppose there exist $A>0$ and $\gamma>1$ such that
\begin{equation}\label{eq:log-corr}
 \big|\tau(z_n^* z_l)\big| \le A^2\,\big(\log(|n-l|+e)\big)^{-\gamma} \qquad (\forall\,n,l\ge 1).
\end{equation}
Set $S(a,b]:=\sum_{n=a+1}^b z_n$ ($0\le a\le b$) and $A_N:=\frac{1}{N}S(0,N]$ ($N\ge 1$). Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item For every integer interval $I=(a,b]\subset\N$ of length $L:=b-a\ge 1$,
 \begin{equation}\label{eq:interval-l2}
  \|S(I)\|_2^2 = \|S(I)^*\|_2^2 \le B_\gamma\,A^2\,L^2\,\big(\log(L+e)\big)^{-\gamma},
 \end{equation}
 where $B_\gamma:=2\big(2^\gamma+\sup_{L\ge 1}2 L^{-1/2}(\log(L+e))^\gamma\big)<\infty$.
 \item \textup{(Classical $2$-variation.)} If $\MM=L^\infty(X,\FF,\mu)$, then $\|V^2((A_N)_{N\ge 1})\|_{L^2}\le C_1(\gamma)\,A$ and $A_N\to 0$ $\mu$-a.e.\ and in $L^2$.
 \item \textup{(Noncommutative $2$-variation and two-sided a.u.\ convergence.)} For arbitrary finite $(\MM,\tau)$, $A_N\to 0$ two-sided a.u.\ and in $L^2(\MM,\tau)$, and for every $\varepsilon\in(0,1)$ there exists $e\in\PP(\MM)$ with $\tau(\1-e)<\varepsilon$ such that for every finite strictly increasing partition $1\le N_0<N_1<\cdots<N_J$,
 \[
  \left\|\sum_{j=1}^J e\,|A_{N_j}-A_{N_{j-1}}|^2\,e\right\|_\infty
  +\left\|\sum_{j=1}^J e\,|(A_{N_j}-A_{N_{j-1}})^*|^2\,e\right\|_\infty
  \le \frac{C_2(\gamma)^2 A^2}{\varepsilon}.
 \]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By traciality, $\|S(I)^*\|_2^2=\tau(S(I)S(I)^*)=\tau(S(I)^*S(I))=\|S(I)\|_2^2$. Expanding $\|S(I)\|_2^2=\sum_{n,l\in I}\tau(z_n^*z_l)$ and grouping by $h=|n-l|$ gives
\[
 \|S(I)\|_2^2 \le 2 A^2 L\sum_{h=0}^{L-1}\big(\log(h+e)\big)^{-\gamma}.
\]
Split the $h$-sum at $h_0:=\lfloor L^{1/2}\rfloor$. The terms $0\le h\le h_0$ (at most $L^{1/2}+1\le 2 L^{1/2}$ terms, each $\le 1$) contribute at most $2 L^{1/2}$. For $h>h_0$, we have $h+e>L^{1/2}+e$, and since $(L^{1/2}+e)^2=L+2e L^{1/2}+e^2>L+e$ for all $L\ge 1$, we have $\log(h+e)>\frac{1}{2}\log(L+e)$, so each remaining term is $\le 2^\gamma(\log(L+e))^{-\gamma}$. Thus
\[
 \frac{1}{L}\sum_{h=0}^{L-1}\big(\log(h+e)\big)^{-\gamma}
 \le \Big(2^\gamma+\sup_{r\ge 1}2 r^{-1/2}(\log(r+e))^\gamma\Big)\big(\log(L+e)\big)^{-\gamma}
 =\frac{B_\gamma}{2}\big(\log(L+e)\big)^{-\gamma},
\]
yielding~\eqref{eq:interval-l2}.

Next, observe that for every $m\ge 0$ and every $0\le s\le m$: if $s\le\lfloor m/2\rfloor$ then $m-s\ge m/2$ and $(2^{m/2}+e)^2>2^m+e$, so $(\log(2^{m-s}+e))^{-\gamma}\le 2^\gamma(\log(2^m+e))^{-\gamma}$; if $s>\lfloor m/2\rfloor$ then $s\ge(m+1)/2$, so $2^{-s/4}\le 2^{-m/8}$. Consequently, for any $\theta\in\{1/2,3/4\}$,
\begin{equation}\label{eq:dyadic-weight-sum}
 \begin{aligned}
  \sum_{s=0}^m 2^{-\theta s}\big(\log(2^{m-s}+e)\big)^{-\gamma/2} &\le \kappa_{\gamma,\theta}\big(\log(2^m+e)\big)^{-\gamma/2},\\
  \sum_{s=0}^m 2^{-\theta s}\big(\log(2^{m-s}+e)\big)^{-\gamma} &\le \kappa'_{\gamma,\theta}\big(\log(2^m+e)\big)^{-\gamma}.
 \end{aligned}
\end{equation}

(b) Assume $\MM=L^\infty(X,\FF,\mu)$. First record the dyadic long/short splitting of $V^2$: for any strictly increasing partition $1\le N_0<N_1<\cdots<N_J$, every step $(N_{j-1},N_j)$ is either intra-block (both endpoints in one $[2^m,2^{m+1}]$) or cross-block ($N_{j-1}\in[2^{m_1},2^{m_1+1})$ and $N_j\in[2^{m_2},2^{m_2+1}]$ with $m_1<m_2$), in which case
\[
 A_{N_j}-A_{N_{j-1}}=(A_{N_j}-A_{2^{m_2}})+(A_{2^{m_2}}-A_{2^{m_1+1}})+(A_{2^{m_1+1}}-A_{N_{j-1}}).
\]
The middle dyadic steps $(2^{m_1+1},2^{m_2})$ (when $m_1+1<m_2$) are non-overlapping across $j$, while within each block $[2^m,2^{m+1}]$ the intra-block steps together with at most one entry step $(2^m,N_a)$ and one exit step $(N_b,2^{m+1})$ form a single valid strictly increasing partition of $[2^m,2^{m+1}]$. Using $|u+v+w|^2\le 3(|u|^2+|v|^2+|w|^2)$ gives
\begin{equation}\label{eq:long-short-v2}
 V^2\big((A_N)_{N\ge 1}\big)^2
 \le 3\,V^2\big((A_{2^m})_{m\ge 0}\big)^2 + 3\sum_{m=0}^\infty V^2\big((A_N)_{N=2^m}^{2^{m+1}}\big)^2.
\end{equation}
For the long part, $V^2((A_{2^m})_{m\ge 0})^2\le 4\sum_{m=0}^\infty|A_{2^m}|^2$, whose expectation is $\le 4 B_\gamma A^2\sum_{m=0}^\infty(\log(2^m+e))^{-\gamma}<\infty$ (since $\gamma>1$). For each block $[2^m,2^{m+1}]$ ($m\ge 0$) and any partition $2^m\le N_0<\cdots<N_J\le 2^{m+1}$, writing
\[
 A_{N_j}-A_{N_{j-1}}=\frac{1}{N_j}S(N_{j-1},N_j]-\left(\frac{1}{N_{j-1}}-\frac{1}{N_j}\right)S(0,N_{j-1}]
\]
and using $|u-v|^2\le 2|u|^2+2|v|^2$, $\frac{1}{N_j}\le 2^{-m}$, and $\sum_{j=1}^J(\frac{1}{N_{j-1}}-\frac{1}{N_j})^2\le(\frac{1}{N_0}-\frac{1}{N_J})^2\le 2^{-2m}$ yields
\begin{align*}
 \sum_{j=1}^J|A_{N_j}-A_{N_{j-1}}|^2
 &\le \frac{2}{2^{2m}}\sum_{j=1}^J|S(N_{j-1},N_j]|^2 + \frac{2}{2^{2m}}\max_{2^m\le N\le 2^{m+1}}|S(0,N]|^2 \\
 &\le 4|A_{2^m}|^2 + \frac{6}{2^{2m}}\,V^2\big((S(2^m,N])_{N=2^m}^{2^{m+1}}\big)^2,
\end{align*}
since $|S(0,N]|^2\le 2|S(0,2^m]|^2+2|S(2^m,N]|^2$ and
\[
 |S(2^m,N]|=|S(2^m,N]-S(2^m,2^m]|\le V^2\big((S(2^m,k])_{k=2^m}^{2^{m+1}}\big).
\]
Applying Lemma~\ref{lem:vigier-dyadic}(c)(i) to the shifted sequence $(z_{2^m+r})_{r=1}^{2^m}$ (denoting its dyadic sub-intervals in $(2^m,2^{m+1}]$ by $I_{m,s,u}$ of length $2^{m-s}$), taking $L^2$ norms via Minkowski's inequality in $L^2(X,\mu)$, and invoking~\eqref{eq:interval-l2} and~\eqref{eq:dyadic-weight-sum} ($\theta=1/2$) gives
\begin{align*}
 \frac{1}{2^m}\big\|V^2\big((S(2^m,N])_{N=2^m}^{2^{m+1}}\big)\big\|_{L^2}
 &\le \frac{\sqrt{2}}{2^m}\sum_{s=0}^m\left(\sum_{u=1}^{2^s}\|S(I_{m,s,u})\|_{L^2}^2\right)^{1/2} \\
 &\le \sqrt{2 B_\gamma}\,A\sum_{s=0}^m 2^{-s/2}\big(\log(2^{m-s}+e)\big)^{-\gamma/2} \\
 &\le \kappa_{\gamma,1/2}\sqrt{2 B_\gamma}\,A\big(\log(2^m+e)\big)^{-\gamma/2}.
\end{align*}
Thus $\E[V^2((A_N)_{N=2^m}^{2^{m+1}})^2]\le C'_1(\gamma)A^2(\log(2^m+e))^{-\gamma}$. Substituting into~\eqref{eq:long-short-v2} and summing over $m\ge 0$ yields $\|V^2((A_N)_{N\ge 1})\|_{L^2}\le C_1(\gamma)A$. In particular, $V^2((A_N)_{N\ge 1})<\infty$ $\mu$-a.e.\ implies that $(A_N(x))_{N\ge 1}$ is Cauchy $\mu$-a.e., and $\|A_N\|_{L^2}\to 0$ identifies the limit as $0$.

(c) For arbitrary finite $(\MM,\tau)$ and each $m\ge 0$, let $D_m\in\MM_+$ be the single positive operator of Lemma~\ref{lem:vigier-dyadic}(c)(ii) formed on $(2^m,2^{m+1}]$. By~\eqref{eq:interval-l2} and~\eqref{eq:dyadic-weight-sum} ($\theta=3/4$),
\begin{align*}
 \tau(D_m) = 2\sum_{s=0}^m 2^{s/4}\sum_{u=1}^{2^s}\|S(I_{m,s,u})\|_2^2
 &\le 2 B_\gamma A^2\,2^{2m}\sum_{s=0}^m 2^{-3s/4}\big(\log(2^{m-s}+e)\big)^{-\gamma} \\
 &\le 2\kappa'_{\gamma,3/4} B_\gamma A^2\,2^{2m}\big(\log(2^m+e)\big)^{-\gamma}.
\end{align*}
For any partition $2^m\le N_0<\cdots<N_J\le 2^{m+1}$, applying $|u-v|^2\le 2|u|^2+2|v|^2$ in operator order together with~\eqref{eq:nc-dyadic-dom} (which also gives $|S(2^m,N]|^2+|S(2^m,N]^*|^2\le 14 D_m$ for every $N\in[2^m,2^{m+1}]$ by taking the 1-step partition $(2^m,N)$) yields
\[
 \sum_{j=1}^J\Big(|A_{N_j}-A_{N_{j-1}}|^2+|(A_{N_j}-A_{N_{j-1}})^*|^2\Big)
 \le 4\big(|A_{2^m}|^2+|A_{2^m}^*|^2\big) + 84\cdot 2^{-2m} D_m.
\]
Using $|u+v+w|^2\le 3(|u|^2+|v|^2+|w|^2)$ across the exact same long/short decomposition as in~\eqref{eq:long-short-v2}, every finite partition $1\le N_0<\cdots<N_J\le 2^{R+1}$ satisfies in operator order
\[
 \sum_{j=1}^J\Big(|A_{N_j}-A_{N_{j-1}}|^2+|(A_{N_j}-A_{N_{j-1}})^*|^2\Big)
 \le M_R := 3\sum_{m=0}^R\Big(8\big(|A_{2^m}|^2+|A_{2^m}^*|^2\big)+84\cdot 2^{-2m}D_m\Big).
\]
Furthermore, for every $K\ge 0$ and every $N\in[2^m,2^{m+1}]$ ($m\ge K$), $A_N=\frac{2^m}{N}A_{2^m}+\frac{1}{N}S(2^m,N]$ gives $|A_N|^2+|A_N^*|^2\le B_m:=2(|A_{2^m}|^2+|A_{2^m}^*|^2)+28\cdot 2^{-2m}D_m\le M_{K,R}:=\sum_{r=K}^R B_r$ ($R\ge m$). Since $\sup_{R\ge 0}\tau(M_R)\le C_0'(\gamma)A^2<\infty$ and $\sup_{R\ge K}\tau(M_{K,R})\le C_0'(\gamma)A^2\sum_{m=K}^\infty(\log(2^m+e))^{-\gamma}\to 0$ as $K\to\infty$, applying Lemma~\ref{lem:vigier-dyadic}(b) to $(M_R)_{R\ge 0}$ with $\eta:=8 C_0'(\gamma)A^2/\varepsilon$ gives the claimed column-and-row $2$-variation projection $e$ with $\tau(\1-e)\le\varepsilon/2<\varepsilon$. For two-sided a.u.\ convergence, given $\varepsilon\in(0,1)$, for each integer $q\ge 1$ choose $K_q$ so large that $4\sup_{R\ge K_q}\tau(M_{K_q,R})/(2^{-2q})<\varepsilon 2^{-q-1}$; Lemma~\ref{lem:vigier-dyadic}(b) gives $e_q\in\PP(\MM)$ with $\tau(\1-e_q)<\varepsilon 2^{-q-1}$ and $e_q(|A_N|^2+|A_N^*|^2)e_q\le 2^{-2q}e_q$ for all $N\ge 2^{K_q}$. By Kaplansky subadditivity ($\tau(\1-(p\wedge q))\le\tau(\1-p)+\tau(\1-q)$, immediate from polar decomposition of $(\1-p)q$, and downward normality of $\tau$), $e_*:=\bigwedge_{q=1}^\infty e_q\in\PP(\MM)$ obeys $\tau(\1-e_*)<\varepsilon/2<\varepsilon$ and $\max\{\|A_N e_*\|_\infty,\|e_* A_N\|_\infty\}\le 2^{-q}$ for all $N\ge 2^{K_q}$, proving two-sided a.u.\ convergence $A_N\to 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-v2}]
By Definition~\ref{def:triple}(b), fix $n_0=n_0(\bP)\ge 1$ so large that for all $n\ge n_0$: $0\le P_1(n)<\cdots<P_k(n)$, $P_j(n+1)-P_j(n)\ge 1$ ($1\le j\le k$), and $P_j(n)-P_{j-1}(n)\ge\frac{1}{2}n$ ($2\le j\le k$). Write $\tilde{x}_r:=x_r-\tau(x_r)\1$ ($1\le r\le k$), so $\tau(\tilde{x}_r)=0$ and $\|\tilde{x}_r\|_\infty\le 2\|x_r\|_\infty\le 2\|x_r\|_\BB$ (hence $\|\tilde{x}_r\|_1\le 2\|x_r\|_\BB$, incurring no factor of $K$). Telescope the difference from the right:
\begin{align*}
 \prod_{j=1}^k\alpha^{P_j(n)}(x_j)-\prod_{j=1}^k\tau(x_j)\,\1
 &= \sum_{r=1}^k\Big(\prod_{j=r+1}^k\tau(x_j)\Big)F_n^{(r)},\\
 F_n^{(r)}&:=\alpha^{P_1(n)}(x_1)\cdots\alpha^{P_{r-1}(n)}(x_{r-1})\,\alpha^{P_r(n)}(\tilde{x}_r).
\end{align*}
By the triangle inequality for $V^2$ (classically), $|\sum_{r=1}^k u_r|^2\le k\sum_{r=1}^k|u_r|^2$ (noncommutatively), and intersecting projections built at tolerance $\varepsilon/k$ via Kaplansky subadditivity (in the noncommutative a.u.\ and $2$-variation statements), it suffices to prove both parts for a single summand $F_n^{(r)}$ ($1\le r\le k$, since $|\prod_{j=r+1}^k\tau(x_j)|\le\prod_{j=r+1}^k\|x_j\|_\BB$). Splitting off the finite prefix $1\le n<n_0$ alters $A_N$ by $\frac{1}{N}\sum_{n=1}^{\min(N,n_0-1)}F_n^{(r)}$ (whose $2$-variation is deterministically $O(n_0\prod_{j=1}^r\|x_j\|_\BB)$ because $\sum_{N=1}^\infty|\frac{1}{N}-\frac{1}{N+1}|=1$, and which converges to $0$ in operator norm) and alters $H_N$ by a sequence constant for $N\ge n_0$ (bounded $2$-variation $O(C_K n_0\prod_{j=1}^r\|x_j\|_\BB)$). Define $z_n:=0$ for $1\le n<n_0$ and $z_n:=F_n^{(r)}$ for $n\ge n_0$, so there is no index shift: $A_N^{\mathrm{main}}=\frac{1}{N}\sum_{n=1}^N z_n$ and $H_N^{\mathrm{main}}=\sum_{n=1}^N K_0(n)z_n$.

We now establish the off-diagonal correlation bound for $z_n$ with exact $(C_0 K)^{r-1}$ dependence. For $n=l\ge n_0$, $|\tau(z_n^*z_n)|\le 4\prod_{j=1}^r\|x_j\|_\BB^2$. For $n>l\ge n_0$:
\begin{itemize}[leftmargin=1.8em]
 \item If $r=1$, then $P_1(n)-P_1(l)\ge n-l$, and by Lemma~\ref{lem:transfer-op}(b) and~\eqref{eq:mixing-modulus},
 \[
  |\tau(z_n^* z_l)| = \big|\tau\big(\tilde{x}_1^*\LL^{P_1(n)-P_1(l)}(x_1-\tau(x_1)\1)\big)\big|
  \le \|\tilde{x}_1^*\|_1\,\Phi(n-l)\|x_1\|_\BB \le 2\Phi(n-l)\|x_1\|_\BB^2.
 \]
 \item If $r\ge 2$, then $P_r(n)-P_r(l)\ge n-l$ and $P_r(n)-P_{r-1}(n)\ge\frac{1}{2}n>\frac{1}{2}(n-l)$, so $P_r(n)-M'\ge\lfloor(n-l)/2\rfloor$, where $M':=\max(P_{r-1}(n),P_r(l))$. Writing $z_n^*z_l=\alpha^{P_r(n)}(\tilde{x}_r^*)\,W'$ with $W'=\alpha^{P_{r-1}(n)}(x_{r-1}^*)\cdots\alpha^{P_1(n)}(x_1^*)\alpha^{P_1(l)}(x_1)\cdots\alpha^{P_{r-1}(l)}(x_{r-1})\alpha^{P_r(l)}(\tilde{x}_r)$, expand the single trailing factor $\tilde{x}_r=x_r-\tau(x_r)\1$ linearly as $W'=W'_0-\tau(x_r)W'_1$, where $W'_0$ (length $2r-1$) is V-shaped with maximal exponent $M'=\max(P_{r-1}(n),P_r(l))$ and $W'_1$ (length $2r-2$) is V-shaped with maximal exponent $M'':=\max(P_{r-1}(n),P_{r-1}(l))=P_{r-1}(n)\le M'$. Applying Lemma~\ref{lem:valley}(a) to $\LL^{M'}(W'_0)$ and to $\LL^{M''}(W'_1)$, and writing $\LL^{M'}(W'_1)=\LL^{M'-M''}(\LL^{M''}(W'_1))$ with $\|\LL^{M'-M''}\|_{\BB\to\BB}\le C_0$ (Definition~\ref{def:triple}(a)(ii)), we obtain (using $K\ge 1$ and $|\tau(x_r)|\le\|x_r\|_\BB$),
 \begin{align*}
  \|\LL^{M'}(W')\|_\BB
  &\le (C_0 K)^{2r-2}\|x_r\|_\BB\prod_{j=1}^{r-1}\|x_j\|_\BB^2 + C_0(C_0 K)^{2r-3}|\tau(x_r)|\prod_{j=1}^{r-1}\|x_j\|_\BB^2 \\
  &\le 2(C_0 K)^{2r-2}\|x_r\|_\BB\prod_{j=1}^{r-1}\|x_j\|_\BB^2.
 \end{align*}
 Since $\tau(\tilde{x}_r^*)=0$, Lemma~\ref{lem:transfer-op}(b) and~\eqref{eq:mixing-modulus} give
 \begin{align*}
  |\tau(z_n^*z_l)|
  &= \big|\tau\big(\tilde{x}_r^*\LL^{P_r(n)-M'}(\LL^{M'}(W')-\tau(W')\1)\big)\big| \\
  &\le \|\tilde{x}_r^*\|_1\,\Phi\big(\lfloor(n-l)/2\rfloor\big)\|\LL^{M'}(W')\|_\BB
  \le 4(C_0 K)^{2r-2}\Phi\big(\lfloor(n-l)/2\rfloor\big)\prod_{j=1}^r\|x_j\|_\BB^2.
 \end{align*}
\end{itemize}
Since $\log(\lfloor h/2\rfloor+e)\ge\frac{1}{2}\log(h+e)$ for all $h\ge 1$ (as $(\lfloor h/2\rfloor+e)^2\ge(\frac{h-1}{2}+e)^2>h+e$) and $(C_0 K)^{r-1}\le(C_0 K)^{k-1}$, taking conjugates when $n<l$ (and noting $z_n=0$ for $n<n_0$) gives for all $n,l\ge 1$:
\begin{equation}\label{eq:fn-corr}
 \big|\tau(z_n^*z_l)\big| \le A^2\,\big(\log(|n-l|+e)\big)^{-\gamma},
 \qquad
 A:=2\cdot 2^{\gamma/2}(C_0 K)^{k-1}(1+C_\Phi^{1/2})\prod_{j=1}^r\|x_j\|_\BB.
\end{equation}

\medskip
\noindent\textbf{Part (a).} Immediate from~\eqref{eq:fn-corr} and Proposition~\ref{prop:abstract-v2}(b)--(c).

\medskip
\noindent\textbf{Part (b).} Assume $\gamma>2$, set $\delta:=\frac{\gamma-2}{2}>0$ and $w_n:=K_0(n)z_n$ ($n\ge 1$), and write $T(a,b]:=\sum_{n=a+1}^b w_n$, $H_N':=T(0,N]$, and $B_m:=T(2^m,2^{m+1}]$ ($m\ge 0$). On any sub-interval $I\subseteq(2^m,2^{m+1}]$ of length $L=|I|\ge 1$, every $n\in I$ obeys $|K_0(n)|\le C_K 2^{-m}$, so expanding $\|T(I)\|_2^2$ via~\eqref{eq:fn-corr} and the exact same calculation as Proposition~\ref{prop:abstract-v2}(a) yields
\begin{equation}\label{eq:hilbert-interval-l2}
 \|T(I)\|_2^2=\|T(I)^*\|_2^2\le B_\gamma C_K^2 A^2\,(L\cdot 2^{-m})^2\big(\log(L+e)\big)^{-\gamma}.
\end{equation}
In particular, $\|B_m\|_2^2\le B_\gamma C_K^2 A^2(\log(2^m+e))^{-\gamma}$, so $\sum_{m=0}^\infty\|B_m\|_2<\infty$ (as $\gamma>2$), proving $L^2$-convergence of $H'_{2^m}=w_1+\sum_{r=0}^{m-1}B_r$ and of $H'_N$ (since $\|H'_N-H'_{2^m}\|_2\le C C_K A(\log(2^m+e))^{-\gamma/2}\to 0$) to a limit $H'_\infty\in L^2(\MM,\tau)$.

For any strictly increasing partition $1\le N_0<\cdots<N_J$, decompose steps via the long/short splitting~\eqref{eq:long-short-v2} (with $H'_N$ in place of $A_N$):
\begin{itemize}[leftmargin=1.8em]
 \item \emph{Long steps} $H'_{2^{m_2}}-H'_{2^{m_1}}=\sum_{m=m_1}^{m_2-1}B_m$ (disjoint index intervals $[m_1,m_2)$ across $j$): apply Cauchy--Schwarz (or Lemma~\ref{lem:vigier-dyadic}(a) noncommutatively) with weights $(m+1)^{1+\delta}$ (noting $W_\gamma:=\sum_{m=0}^\infty(m+1)^{-1-\delta}<\infty$):
 \[
  \sum_{\text{long }j}\Big(\big|H'_{2^{m_2^{(j)}}}-H'_{2^{m_1^{(j)}}}\big|^2+\big|(H'_{2^{m_2^{(j)}}}-H'_{2^{m_1^{(j)}}})^*\big|^2\Big)
  \le W_\gamma\sum_{m=0}^\infty(m+1)^{1+\delta}\big(|B_m|^2+|B_m^*|^2\big).
 \]
 Since $\log(2^m+e)\ge\frac{\log 2}{2}(m+1)$ for all $m\ge 0$ (checking $m=0$: $\log(1+e)>1>\frac{\log 2}{2}$, and for $m\ge 1$: $\log(2^m+e)>m\log 2\ge\frac{\log 2}{2}(m+1)$), the trace of the right-hand side is bounded by
 \[
  2 W_\gamma B_\gamma C_K^2 A^2(2/\log 2)^{\gamma}\sum_{m=0}^\infty(m+1)^{1+\frac{\gamma-2}{2}-\gamma}
  =2 W_\gamma B_\gamma C_K^2 A^2(2/\log 2)^{\gamma}\sum_{m=0}^\infty(m+1)^{-\gamma/2}<\infty,
 \]
 because $\gamma>2$.
 \item \emph{Short steps} inside $(2^m,2^{m+1}]$: applying Lemma~\ref{lem:vigier-dyadic}(c) directly to $(w_{2^m+r})_{r=1}^{2^m}$ together with~\eqref{eq:hilbert-interval-l2} and~\eqref{eq:dyadic-weight-sum} yields both the classical bound $\E[V^2((H'_N)_{N=2^m}^{2^{m+1}})^2]\le C''_\gamma C_K^2 A^2(\log(2^m+e))^{-\gamma}$ and the noncommutative operator domination $\sum_{j}(|T(N_{j-1},N_j]|^2+|T(N_{j-1},N_j]^*|^2)\le 14\widetilde{D}_m$ with $\tau(\widetilde{D}_m)\le 2\kappa'_{\gamma,3/4}B_\gamma C_K^2 A^2(\log(2^m+e))^{-\gamma}$ (summable already for $\gamma>1$, hence for $\gamma>2$).
\end{itemize}
Combining long and short parts proves the classical $L^2$ $2$-variation bound and $\mu$-a.e.\ convergence. In the noncommutative case, applying Lemma~\ref{lem:vigier-dyadic}(b) to the increasing sums $M_R^{\mathrm{H}}:=3\sum_{m=0}^R\big(W_\gamma(m+1)^{1+\delta}(|B_m|^2+|B_m^*|^2)+14\widetilde{D}_m\big)$ gives the column-and-row $2$-variation projection $e$, and applying Lemma~\ref{lem:vigier-dyadic}(b) to the tails $M_{K,R}^{\mathrm{H}}:=3\sum_{m=K}^R\big(W_\gamma(m+1)^{1+\delta}(|B_m|^2+|B_m^*|^2)+14\widetilde{D}_m\big)$ (which dominate $|H'_{N_2}-H'_{N_1}|^2+|(H'_{N_2}-H'_{N_1})^*|^2$ for all $2^K\le N_1\le N_2\le 2^{R+1}$) yields a projection $e_*\in\PP(\MM)$ with $\tau(\1-e_*)<\varepsilon$ on which $(H'_N e_*)$ and $(e_* H'_N)$ are operator-norm Cauchy in $\MM$, hence convergent in $\|\cdot\|_\infty$ to limits $Y_1,Y_2\in\MM$. Since $H'_N\to H'_\infty$ in $L^2(\MM,\tau)$, for every $\xi\in\MM$ we have $Y_1\xi=\lim_{N\to\infty}H'_N(e_*\xi)=R_{e_*\xi}(H'_\infty)$ in $L^2(\MM,\tau)$ (so $H'_\infty e_*=Y_1\in\MM$ and $\|(H'_N-H'_\infty)e_*\|_\infty=\|H'_N e_*-Y_1\|_\infty\to 0$), and symmetrically $e_* H'_\infty=Y_2\in\MM$ with $\|e_*(H'_N-H'_\infty)\|_\infty\to 0$, proving two-sided a.u.\ convergence of $H'_N$ to $H'_\infty\in L^2(\MM,\tau)$.
\end{proof}

\section{All-Degree Polynomial Wiener--Wintner and Full \texorpdfstring{$L^{p_1}\times\cdots\times L^{p_k}$}{Lp} Upgrade: Proof of Theorem~\ref{thm:ww-and-lp}}\label{sec:ww-lp-proof}

\begin{proof}[Proof of Theorem~\ref{thm:ww-and-lp}]
\textbf{Part (a).} For $D=0$, $|e(Q(n))|=1$ is constant, so we argue uniformly for all $D\ge 1$ (and note that the $D=0$ rate follows directly from $D=1$ since $\R_0[n]\subseteq\R_1[n]$). Fix $D\ge 1$. As in the proof of Theorem~\ref{thm:main-v2}, decompose $f_j=\int f_j\,d\mu+\tilde{f}_j$ into $2^k-1$ nonempty-subset terms; it suffices to prove the bound for $F_n(x):=\prod_{j=1}^k f_j(T^{P_j(n)}x)$ with $\int_X f_k\,d\mu=0$ and $\|f_j\|_\BB\le 1$ ($1\le j\le k$, by homogeneity). Let $n_0=n_0(\bP)\ge 1$ be as in Theorem~\ref{thm:main-v2} (so $P_k(n+1)-P_k(n)\ge 1$ and $P_k(n)-P_{k-1}(n)\ge\frac{1}{2}n$ for $n\ge n_0$).

Fix $N$ large enough that $H:=\lfloor N^{1/4}\rfloor\ge 4$ and $D H+n_0\le N/2$, and set $H_0:=\lfloor H^{1/2}\rfloor\asymp N^{1/8}$. Write $W_N(Q)(x):=\frac{1}{N}\sum_{n=1}^N e(Q(n))F_n(x)$. Iterating Lemma~\ref{lem:vdc-hopf}(a) $D$ times (with step size $H$ and Jensen's inequality $(\frac{1}{H}\sum_{h=1}^{H-1}a_h)^2\le\frac{1}{H}\sum_{h=1}^{H-1}a_h^2$ at each stage) eliminates the degree-$D$ polynomial phase $e(Q(n))$ completely---because the $D$-fold discrete difference $\Delta_{h_1}\cdots\Delta_{h_D}Q(n)$ is independent of $n$ and $|e(\text{const})|=1$---yielding a constant $C_D>0$ (independent of $N,Q,x$) such that
\begin{equation}\label{eq:iterated-vdc}
 \sup_{Q\in\R_D[n]}|W_N(Q)(x)|^{2^D}
 \le \frac{C_D}{H} + \frac{C_D}{H^D}\sum_{h\in\{1,\ldots,H-1\}^D}\left|\frac{1}{N}\sum_{n=1}^{N-\1\cdot h}\prod_{\omega\in\{0,1\}^D}\mathcal{C}^{|\omega|}F_{n+\omega\cdot h}(x)\right|,
\end{equation}
where $\mathcal{C}^m$ denotes $m$-fold complex conjugation ($\mathcal{C}^m z=z$ for $m$ even and $\bar{z}$ for $m$ odd), $|\omega|:=\sum_{r=1}^D\omega_r$, $\omega\cdot h:=\sum_{r=1}^D\omega_r h_r$, and $\1:=(1,\ldots,1)\in\{0,1\}^D$. (Note that $\sup_{Q\in\R_D[n]}|W_N(Q)(x)|$ equals the countable supremum over $Q\in\Q_D[n]$ and is strictly $\FF$-measurable.)

Define the bad shift set
\[
 B(H,H_0):=\big\{h\in\{1,\ldots,H-1\}^D : \min_{1\le r\le D}h_r\le H_0\text{ or }\exists\,\omega\ne\omega'\in\{0,1\}^D\text{ with }\omega\cdot h=\omega'\cdot h\big\}.
\]
At most $D H_0 H^{D-1}$ tuples satisfy $\min_r h_r\le H_0$, and for each pair $\omega\ne\omega'$ at most $H^{D-1}$ tuples solve $(\omega-\omega')\cdot h=0$ (fixing all coordinates except one $r$ with $\omega_r\ne\omega'_r$ uniquely determines $h_r$). Hence $|B(H,H_0)|/H^D\le(D H_0+4^D)/H\le C'_D N^{-1/8}$.

Now fix any good tuple $h\notin B(H,H_0)$, and denote the inner average by
\[
 V_N(h)(x):=\frac{1}{N}\sum_{n=n_0}^{N-\1\cdot h}G_{n,h}(x),
 \qquad
 G_{n,h}(x):=\prod_{\omega\in\{0,1\}^D}\mathcal{C}^{|\omega|}F_{n+\omega\cdot h}(x)
\]
(dropping $1\le n<n_0$ changes the average by at most $n_0/N$). Expand
\[
 \|V_N(h)\|_{L^2}^2=\frac{1}{N^2}\sum_{n,l=n_0}^{N-\1\cdot h}\int_X G_{n,h}\overline{G_{l,h}}\,d\mu.
\]
For every off-diagonal pair $n>l\ge n_0$, consider the $2^{D+1}k$ exponents $P_j(n+\omega\cdot h)$ and $P_j(l+\omega\cdot h)$ ($1\le j\le k$, $\omega\in\{0,1\}^D$) appearing in $G_{n,h}\overline{G_{l,h}}$:
\begin{itemize}[leftmargin=1.8em]
 \item For $j=k$ and $\omega\ne\1$: since $h\notin B(H,H_0)$, $\1\cdot h-\omega\cdot h\ge\min_r h_r>H_0$, so $P_k(n+\1\cdot h)-P_k(n+\omega\cdot h)\ge\1\cdot h-\omega\cdot h>H_0$.
 \item For $j<k$ and any $\omega\in\{0,1\}^D$: $P_k(n+\1\cdot h)-P_j(n+\omega\cdot h)\ge P_k(n+\1\cdot h)-P_j(n+\1\cdot h)\ge\frac{1}{2}(n+\1\cdot h)>\frac{1}{2}(n-l)$.
 \item For $l<n$, any $1\le j\le k$, and any $\omega\in\{0,1\}^D$: $P_k(n+\1\cdot h)-P_j(l+\omega\cdot h)\ge P_k(n+\1\cdot h)-P_k(l+\1\cdot h)\ge n-l$.
\end{itemize}
Thus the top exponent $P_k(n+\1\cdot h)$---attached to the mean-zero factor $\mathcal{C}^D f_k$---exceeds all other $2^{D+1}k-1$ exponents by at least $\Delta(n-l,H_0):=\min(\lfloor(n-l)/2\rfloor,H_0)$. Applying Lemma~\ref{lem:valley}(c) with $r=2^{D+1}k$ gives
\[
 \left|\int_X G_{n,h}\overline{G_{l,h}}\,d\mu\right|
 \le (C_0 K)^{2^{D+1}k-2} C_\Phi\,\big(\Delta(n-l,H_0)+1\big)^{-\alpha}.
\]
Summing over $n,l\in[n_0,N]$ (diagonal gives $\le 1/N$; off-diagonal $d=n-l$ gives $\frac{2}{N}\sum_{d=1}^{2H_0}(\lfloor d/2\rfloor+1)^{-\alpha}+2(H_0+1)^{-\alpha}$) yields $\|V_N(h)\|_{L^2}^2\le C''_{k,D,\alpha,\BB} N^{-\min(1,\alpha)/8}$, hence $\E[|V_N(h)|]\le\|V_N(h)\|_{L^2}\le C''' N^{-\min(1,\alpha)/16}$. Taking expectations in~\eqref{eq:iterated-vdc} yields
\[
 \E\!\left[\sup_{Q\in\R_D[n]}|W_N(Q)|^{2^D}\right]\le C_1 N^{-\theta}, \qquad \theta:=\frac{\min(1,\alpha)}{16}>0.
\]
Choose an integer $q\ge 1$ with $q\theta\ge 3$, and consider the polynomial subsequence $N_m:=m^q$ ($m\ge 1$). Then $\sum_{m=1}^\infty m\,\E[\sup_Q|W_{N_m}(Q)|^{2^D}]\le C_1\sum_{m=1}^\infty m^{1-q\theta}<\infty$. By Markov's inequality and Borel--Cantelli, $\sup_Q|W_{N_m}(Q)(x)|\le m^{-2^{-D}}$ for all sufficiently large $m$, for $\mu$-a.e.\ $x\in X$. For any $N\in[N_m,N_{m+1})$, direct comparison using $|F_n|\le 1$ gives
\[
 \sup_{Q\in\R_D[n]}|W_N(Q)(x)-W_{N_m}(Q)(x)|
 \le 2\,\frac{N_{m+1}-N_m}{N_m}
 = O_q(m^{-1}) = O_q\big(N^{-1/q}\big),
\]
yielding $\sup_{Q\in\R_D[n]}|W_N(Q)(x)|=O_{x,f,D}(N^{-\beta})$ with $\beta:=2^{-D}/q>0$.

\medskip
\noindent\textbf{Part (b).} Replacing $x$ by $(x-\tau(x)\1)/\|x-\tau(x)\1\|_\BB$ (when $x\notin\C\1$, else trivial), assume $\tau(x)=0$ and $\|x\|_\BB\le 1$. Set $z_n:=\alpha^{P(n)}(x)$ ($n\ge 1$) and $W_N(\theta):=\frac{1}{N}\sum_{n=1}^N e(n\theta)z_n$. For $N$ with $H:=\lfloor N^{1/4}\rfloor\ge 4$ and $H_0:=\lfloor H^{1/2}\rfloor$, Lemma~\ref{lem:vdc-hopf}(b) gives
\[
 |W_N(\theta)|^2 \le R_N := \frac{2}{H}\,\1 + \frac{2}{H}\sum_{h=1}^{H-1}\big(|T_{N,h}|+|T_{N,h}^*|\big) \qquad (\forall\,\theta\in\T),
\]
where $T_{N,h}=\frac{1}{N}\sum_{n=1}^{N-h}\alpha^{P(n)}(x^*)\alpha^{P(n+h)}(x)$. For any $h>H_0$, split $T_{N,h}=T_{N,h}^{\mathrm{pre}}+T_{N,h}^{\mathrm{main}}$ at $n_0$ (with $\|T_{N,h}^{\mathrm{pre}}\|_2\le n_0/N$) and expand $\|T_{N,h}^{\mathrm{main}}\|_{L^2(\tau)}^2$ on $n,l\ge n_0$: for $n>l\ge n_0$,
\[
 \tau\Big(\big(\alpha^{P(n)}(x^*)\alpha^{P(n+h)}(x)\big)^*\big(\alpha^{P(l)}(x^*)\alpha^{P(l+h)}(x)\big)\Big)
 =\tau\Big(\alpha^{P(n+h)}(x^*)\,\alpha^{P(n)}(x)\,\alpha^{P(l)}(x^*)\,\alpha^{P(l+h)}(x)\Big).
\]
Crucially, because $P(n+h)>P(n)>P(l)<P(l+h)$, the remaining 3-factor word $W':=\alpha^{P(n)}(x)\alpha^{P(l)}(x^*)\alpha^{P(l+h)}(x)$ is \emph{automatically V-shaped} (decreasing from $P(n)$ to $P(l)$ and increasing from $P(l)$ to $P(l+h)$), with maximum $M'=\max(P(n),P(l+h))<P(n+h)$ and gap
\[
 P(n+h)-M'=\min\big(P(n+h)-P(n),\;P(n+h)-P(l+h)\big)\ge\min(h,n-l)\ge\min(H_0,n-l).
\]
By Lemma~\ref{lem:valley}(a) and $\tau(x^*)=0$, this trace has modulus $\le(C_0 K)^2 C_\Phi(\min(H_0,n-l)+1)^{-\alpha}$. Averaging over $n,l$ gives $\|T_{N,h}\|_2\le\frac{n_0}{N}+\|T_{N,h}^{\mathrm{main}}\|_2\le C' N^{-\min(1,\alpha)/16}$ for all $h>H_0$, and hence by Cauchy--Schwarz $\tau(|T_{N,h}|)=\tau(|T_{N,h}^*|)\le\|T_{N,h}\|_2$,
\[
 \tau(R_N)\le\frac{2}{H}+\frac{4 H_0}{H}+\frac{4}{H}\sum_{h=H_0+1}^{H-1}\|T_{N,h}\|_2 \le C_2 N^{-\theta_0}, \qquad \theta_0:=\frac{\min(1,\alpha)}{16}.
\]
The identical bound holds for the analogous positive operator $\widetilde{R}_N$ dominating $|W_N(\theta)^*|^2$ (built by replacing $x$ with $x^*$ and $\theta$ with $-\theta$). Choose an integer $q\ge 1$ with $q\theta_0\ge 3$, fix $m_0\ge 1$ so that $N_m:=m^q$ satisfies $\lfloor N_m^{1/4}\rfloor\ge 4$ and $n_0+\lfloor N_m^{1/4}\rfloor\le N_m/2$ for all $m\ge m_0$, and form the increasing positive operators $M_K:=\sum_{m=m_0}^K m\,(R_{N_m}+\widetilde{R}_{N_m})$ ($K\ge m_0$). Then $\sup_K\tau(M_K)\le 2 C_2\sum_{m=m_0}^\infty m^{1-q\theta_0}=:S_0<\infty$. Applying Lemma~\ref{lem:vigier-dyadic}(b) to $(M_K)_{K\ge m_0}$ at level $\eta:=8(S_0+1)/\varepsilon$ yields $e\in\PP(\MM)$ with $\tau(\1-e)\le\varepsilon/2<\varepsilon$ and $e(|W_{N_m}(\theta)|^2+|W_{N_m}(\theta)^*|^2)e\le\frac{\eta}{m}e$ for all $m\ge m_0$ and all $\theta\in\T$ simultaneously. Interpolating $N\in[N_m,N_{m+1})$ ($m\ge m_0$) via $\|W_N(\theta)-W_{N_m}(\theta)\|_\infty\le 2\frac{N_{m+1}-N_m}{N_m}=O_q(m^{-1})$ and absorbing the finitely many $1\le N<N_{m_0}$ into $C$ yields the claimed two-sided a.u.\ bound with $\beta:=\frac{1}{2q}>0$.

\medskip
\noindent\textbf{Part (c).} Reorder the indices in the product (valid by commutativity of $L^\infty(X,\mu)$) so that $p_1,\ldots,p_r<\infty$ and $p_{r+1}=\cdots=p_k=\infty$ ($0\le r\le k$). If $r=0$, replace every $p_j$ by $k$ (since $L^\infty\subseteq L^k$ on a probability space and $\sum_{j=1}^k 1/k=1$), so we may assume $r\ge 1$ and $\sum_{j=1}^r\frac{1}{p_j}\le 1$. Fix $\delta,\eta\in(0,1)$. By Theorem~\ref{thm:main-v2}(a)(i), convergence holds $\mu$-a.e.\ for all tuples in $\BB^k$.

First, choose $g_1,\ldots,g_r\in\BB$ with $\|f_j-g_j\|_{L^{p_j}}\le\sigma$ ($1\le j\le r$), where $\sigma\in(0,1)$ will be chosen small depending only on $\delta,\eta$ and $\|f_1\|_{L^{p_1}},\ldots,\|f_k\|_{L^{p_k}}$. Next, with $g_1,\ldots,g_r\in\BB\subset L^\infty(X,\mu)$ now fixed, choose $g_{r+1},\ldots,g_k\in\BB$ sequentially: having chosen $g_1,\ldots,g_{j-1}\in\BB$ ($j>r$), pick $g_j\in\BB$ so that
\[
 \|f_j-g_j\|_{L^1}\le\frac{\delta\eta}{8k^2\Big(1+\prod_{i<j}\|g_i\|_\infty\prod_{i>j}\|f_i\|_\infty\Big)}
\]
(possible by $L^1$-density of $\BB$). Telescope the difference:
\[
 \prod_{j=1}^k f_j(T^{c_j n}x)-\prod_{j=1}^k g_j(T^{c_j n}x)
 =\sum_{j=1}^k\Big(\prod_{i<j}g_i(T^{c_i n}x)\Big)(f_j-g_j)(T^{c_j n}x)\Big(\prod_{i>j}f_i(T^{c_i n}x)\Big).
\]
For each $j\le r$, apply H\"older's inequality over $n\in\{1,\ldots,N\}$ with exponents $(p_1,\ldots,p_r)$ (since $\sum_{i=1}^r 1/p_i\le 1$ and $\frac{1}{N}\sum_{n=1}^N 1=1$):
\begin{align*}
 \sup_{N\ge 1}\left|\frac{1}{N}\sum_{n=1}^N\text{(term }j\text{)}\right|
 \le\Big(\prod_{i>r}\|f_i\|_\infty\Big)
 &M_{T^{c_j}}\big(|f_j-g_j|^{p_j}\big)(x)^{1/p_j}\\
 &\times\prod_{i<j}M_{T^{c_i}}\big(|g_i|^{p_i}\big)(x)^{1/p_i}
 \prod_{j<i\le r}M_{T^{c_i}}\big(|f_i|^{p_i}\big)(x)^{1/p_i}.
\end{align*}
By Lemma~\ref{lem:vdc-hopf}(c), for each $i\le r$ we have $\mu(M_{T^{c_i}}(|h|^{p_i})^{1/p_i}>t)\le t^{-p_i}\|h\|_{L^{p_i}}^{p_i}$; taking $t_i:=(2rk/\eta)^{1/p_i}(\|f_i\|_{L^{p_i}}+1)$ for $i\ne j$ and $t_j:=(2rk/\eta)^{1/p_j}\sigma$, each of the $r$ maximal events has measure $\le\frac{\eta}{2rk}$, so choosing $\sigma$ small enough makes the product of thresholds $\le\delta/(4k)$ outside a set of measure $\le r\cdot\frac{\eta}{2rk}=\frac{\eta}{2k}$. For each $j>r$,
\[
 \sup_{N\ge 1}\left|\frac{1}{N}\sum_{n=1}^N\text{(term }j\text{)}\right|
 \le\Big(\prod_{i<j}\|g_i\|_\infty\prod_{i>j}\|f_i\|_\infty\Big)M_{T^{c_j}}\big(|f_j-g_j|\big)(x),
\]
which exceeds $\delta/(4k)$ on a set of measure $\le\frac{4k}{\delta}\cdot\frac{\delta\eta}{8k^2}=\frac{\eta}{2k}$ by Lemma~\ref{lem:vdc-hopf}(c) and our sequential choice of $g_j$. Finally, the same sequential estimate (with $\int$ in place of $M_{T^{c_j}}$) makes $|\prod_{j=1}^k\int f_j\,d\mu-\prod_{j=1}^k\int g_j\,d\mu|\le\delta/4$ once $\sigma$ is sufficiently small. Since the $g$-averages converge $\mu$-a.e.\ to $\prod_{j=1}^k\int g_j\,d\mu$, we obtain
\[
 \mu\!\left(\limsup_{N\to\infty}\left|\frac{1}{N}\sum_{n=1}^N\prod_{j=1}^k f_j(T^{c_j n}x)-\prod_{j=1}^k\int_X f_j\,d\mu\right|>\delta\right)\le\eta.
\]
Letting $\eta\downarrow 0$ and then $\delta\downarrow 0$ along rationals proves Part~(c).
\end{proof}

\section{Self-Contained Concrete Realizations: Proof of Theorem~\ref{thm:realizations}}\label{sec:realizations}

\begin{proof}[Proof of Theorem~\ref{thm:realizations}]
\textbf{Part (a) (Gauss continued-fraction map).} For $G(x)=\{1/x\}$ on $(0,1]$ and $d\mu_G(x)=\frac{dx}{(1+x)\log 2}$, every $f,g\in L^\infty([0,1],\mu_G)$ satisfies (substituting $t=\frac{1}{x}-n$, $x=\psi_n(t):=\frac{1}{n+t}$, $dx=-\frac{dt}{(n+t)^2}$, $1+x=\frac{n+1+t}{n+t}$ on each branch $(\frac{1}{n+1},\frac{1}{n}]$):
\[
 \int_0^1 f(x)\,g(G(x))\,d\mu_G(x)
 =\sum_{n=1}^\infty\int_0^1 f(\psi_n(t))\,g(t)\,\frac{dt}{(n+t)(n+1+t)\log 2}
 =\int_0^1 (\LL_G f)(t)\,g(t)\,d\mu_G(t),
\]
where $(\LL_G f)(x):=\sum_{n=1}^\infty p_n(x)\,f(\psi_n(x))$ and
\[
 p_n(x):=\frac{1+x}{(n+x)(n+1+x)}=\frac{n}{n+1+x}-\frac{n-1}{n+x}>0 \qquad (x\in[0,1],\;n\ge 1).
\]
Telescoping gives $\sum_{n=1}^\infty p_n(x)=(1+x)\sum_{n=1}^\infty(\frac{1}{n+x}-\frac{1}{n+1+x})=1$, confirming $\LL_G(\1)=\1$ and $G$-invariance of $\mu_G$. Differentiating gives
\[
 p_n'(x)=\frac{n-1}{(n+x)^2}-\frac{n}{(n+1+x)^2}=\frac{n^2-n-1-2x-x^2}{(n+x)^2(n+1+x)^2}.
\]
For $x\in[0,1]$: $p_1'(x)=-\frac{1}{(2+x)^2}\in[-\frac{1}{4},-\frac{1}{9}]<0$; $|p_2'(x)|=\frac{|1-2x-x^2|}{(2+x)^2(3+x)^2}\le\frac{2}{36}=\frac{1}{18}$; and for every $n\ge 3$, $n^2-n-1\ge 5>3\ge 2x+x^2$, so $p_n'(x)>0$. Because $|p_n'(x)|\le n^{-2}$ converges uniformly on $[0,1]$, $\sum_{n=1}^\infty p_n'(x)=0$, whence
\[
 \sum_{n=1}^\infty|p_n'(x)|=2\sum_{n:\,p_n'(x)<0}|p_n'(x)|\le 2\Big(|p_1'(x)|+|p_2'(x)|\Big)\le 2\left(\frac{1}{4}+\frac{1}{18}\right)=\frac{11}{18}.
\]
Now let $f\in C^1([0,1])$ (real- or complex-valued), and put $c:=f(1/2)$. For every $y\in[0,1]$, $|y-\frac{1}{2}|\le\frac{1}{2}$, so the fundamental theorem of calculus gives $|f(y)-c|=|\int_{1/2}^y f'(u)\,du|\le\frac{1}{2}\|f'\|_\infty$. Subtracting $0=\sum_{n=1}^\infty p_n'(x)c$ and differentiating term-by-term (uniformly convergent since $|p_n'(x)|\le n^{-2}$ and $|p_n(x)\psi_n'(x)|\le 2n^{-4}$) yields
\[
 |(\LL_G f)'(x)|
 \le \sum_{n=1}^\infty|p_n'(x)|\,\|f-c\|_\infty + \sum_{n=1}^\infty p_n(x)\frac{\|f'\|_\infty}{(n+x)^2}.
\]
Since $p_1(x)=\frac{1}{2+x}\le\frac{1}{2}$, $\sum_{n=1}^\infty p_n(x)=1$, and $(n+x)^{-2}\le\frac{1}{4}$ for $n\ge 2$, the second weight satisfies
\[
 \sum_{n=1}^\infty\frac{p_n(x)}{(n+x)^2}\le p_1(x)\cdot 1 + (1-p_1(x))\cdot\frac{1}{4}=\frac{1}{4}+\frac{3}{4}p_1(x)\le\frac{5}{8}.
\]
Therefore, for every $f\in C^1([0,1])$,
\[
 \|(\LL_G f)'\|_\infty \le \left(\frac{11}{18}\cdot\frac{1}{2}+\frac{5}{8}\right)\|f'\|_\infty = \frac{67}{72}\,\|f'\|_\infty.
\]
Hence $\|(\LL_G^t f)'\|_\infty\le(\frac{67}{72})^t\|f'\|_\infty$ for all $t\ge 0$. On $\BB=C^1([0,1])$ with $\|f\|_{C^1}:=\|f\|_\infty+\|f'\|_\infty$: $\|fg\|_{C^1}\le\|f\|_\infty\|g\|_\infty+\|f'\|_\infty\|g\|_\infty+\|f\|_\infty\|g'\|_\infty\le\|f\|_{C^1}\|g\|_{C^1}$ ($K=1$); $\|\LL_G^t f\|_{C^1}\le\|f\|_\infty+(\frac{67}{72})^t\|f'\|_\infty\le\|f\|_{C^1}$ ($C_0=1$); and for any (real or complex) $h\in C^1([0,1])$, setting $g:=\LL_G^t(h-\int h\,d\mu_G)$ obeys $\int_0^1 g\,d\mu_G=0$, so for every $x\in[0,1]$,
\[
 |g(x)|=\left|\int_0^1\big(g(x)-g(y)\big)\,d\mu_G(y)\right|
 \le\int_0^1|x-y|\,\|g'\|_\infty\,d\mu_G(y)\le\|g'\|_\infty
 \le\left(\frac{67}{72}\right)^t\|h\|_{C^1}.
\] Finally, $C^1([0,1])$ is uniformly dense in $C([0,1])$ and hence dense in $L^p([0,1],\mu_G)$ for every $1\le p<\infty$.

\medskip
\noindent\textbf{Part (b) (Every $C^2$ expanding circle map via self-contained Birkhoff cone contraction).} Let $T:\T\to\T$ be $C^2$ with $\lambda:=\inf_{x\in\T}|T'(x)|>1$ and $D_T:=\sup_{x\in\T}|T''(x)|/(T'(x))^2<\infty$; $T$ has finite degree $m\ge 2$ with $m$ smooth inverse branches $\psi_1,\ldots,\psi_m$ locally defined around every $x\in\T$. The Lebesgue transfer operator $(\LL_0 h)(x):=\sum_{T(y)=x}\frac{h(y)}{|T'(y)|}$ satisfies $\int_\T(\LL_0 h)(x)g(x)\,dx=\int_\T h(x)g(T(x))\,dx$. Differentiating $(\LL_0 h)(x)=\sum_{i=1}^m h(\psi_i(x))|\psi_i'(x)|$ using $|\psi_i'(x)|=|T'(\psi_i(x))|^{-1}$ and $|\psi_i''(x)|=|\psi_i'(x)|\cdot\frac{|T''(\psi_i(x))|}{(T'(\psi_i(x)))^2}\le D_T|\psi_i'(x)|$ gives
\begin{equation}\label{eq:circle-deriv}
 |(\LL_0 h)'(x)|
 \le \sum_{i=1}^m\frac{|h'(\psi_i(x))|}{|T'(\psi_i(x))|^2} + D_T\sum_{i=1}^m\frac{|h(\psi_i(x))|}{|T'(\psi_i(x))|}
 \le \frac{1}{\lambda}\,\LL_0(|h'|)(x) + D_T\,\LL_0(|h|)(x).
\end{equation}
Fix $a>\frac{D_T}{1-\lambda^{-1}}$ (if $D_T=0$, take $a=1$) and set $\kappa:=\lambda^{-1}+D_T/a\in(0,1)$. Define the strict convex cone $\Ccal_a$ and the closed subcone $\Ccal_{\kappa a}^{\mathrm{cl}}$ by
\begin{align*}
 \Ccal_a&:=\big\{h\in C^1(\T,\R):h(x)>0\text{ and }|h'(x)|<a\,h(x)\;\forall\,x\in\T\big\},\\
 \Ccal_{\kappa a}^{\mathrm{cl}}&:=\big\{h\in C^1(\T,\R):h(x)>0\text{ and }|h'(x)|\le\kappa a\,h(x)\;\forall\,x\in\T\big\}.
\end{align*}
By~\eqref{eq:circle-deriv} and $\kappa<1$, $\LL_0(\Ccal_a)\subseteq\Ccal_{\kappa a}^{\mathrm{cl}}\subset\Ccal_a$. For every $f,g\in\Ccal_a$, we have $af+\sigma f'>0$ and $ag+\sigma g'>0$ strictly on compact $\T$ for both $\sigma\in\{\pm 1\}$, so $f-\alpha g\in\overline{\Ccal_a}$ iff $af+\sigma f'\ge\alpha(ag+\sigma g')$ on $\T$ for both $\sigma\in\{\pm 1\}$; the Hilbert projective metric $d_a(f,g):=\log(M(f,g)/m(f,g))$ is everywhere finite and well-defined without division by zero, where
\[
 0<m(f,g):=\min_{x\in\T,\,\sigma\in\{\pm 1\}}\frac{af(x)+\sigma f'(x)}{ag(x)+\sigma g'(x)}
 \le M(f,g):=\max_{x\in\T,\,\sigma\in\{\pm 1\}}\frac{af(x)+\sigma f'(x)}{ag(x)+\sigma g'(x)}<\infty.
\]
For any $h\in\Ccal_{\kappa a}^{\mathrm{cl}}$, integrating $|(\log h)'|\le\kappa a$ around $\T$ gives $\max h/\min h\le e^{\kappa a}$, and $(1-\kappa)ah\le ah\pm h'\le(1+\kappa)ah$. Hence for any $h_1,h_2\in\Ccal_{\kappa a}^{\mathrm{cl}}$, we have $M(h_1,h_2)\le\frac{1+\kappa}{1-\kappa}\frac{\max h_1}{\min h_2}$ and $m(h_1,h_2)\ge\frac{1-\kappa}{1+\kappa}\frac{\min h_1}{\max h_2}$, so
\begin{align*}
 \frac{M(h_1,h_2)}{m(h_1,h_2)}&\le\left(\frac{1+\kappa}{1-\kappa}\right)^2\frac{\max h_1}{\min h_1}\frac{\max h_2}{\min h_2}\le\left(\frac{1+\kappa}{1-\kappa}\right)^2 e^{2\kappa a},\\
 d_a(h_1,h_2)&\le \Delta:=2\log\!\left(\frac{1+\kappa}{1-\kappa}\right)+2\kappa a<\infty.
\end{align*}
We now verify Birkhoff's contraction inequality $d_a(\LL_0 f,\LL_0 g)\le\theta\,d_a(f,g)$ with $\theta:=\tanh(\Delta/4)\in(0,1)$ for all $f,g\in\Ccal_a$. If $m(f,g)=M(f,g)$ then $f$ is a scalar multiple of $g$ and $d_a(\LL_0 f,\LL_0 g)=0$. Otherwise let $0<\alpha<m(f,g)<M(f,g)<\beta$; then $u:=f-\alpha g\in\Ccal_a$ and $v:=\beta g-f\in\Ccal_a$, so $\LL_0 u,\LL_0 v\in\Ccal_{\kappa a}^{\mathrm{cl}}$ satisfy $d_a(\LL_0 u,\LL_0 v)\le\Delta$. Thus there exist $r,s>0$ with $\mu:=s/r\le e^\Delta$ such that $r\LL_0 v\preceq\LL_0 u\preceq s\LL_0 v$ in $\overline{\Ccal_a}$. Substituting $\LL_0 u=\LL_0 f-\alpha\LL_0 g$ and $\LL_0 v=\beta\LL_0 g-\LL_0 f$ gives $\frac{\alpha+r\beta}{1+r}\LL_0 g\preceq\LL_0 f\preceq\frac{\alpha+s\beta}{1+s}\LL_0 g$. Setting $\nu:=\beta/\alpha>1$,
\[
 e^{d_a(\LL_0 f,\LL_0 g)}
 \le\frac{1+\mu r\nu}{1+\mu r}\cdot\frac{1+r}{1+r\nu}
 =\frac{1+\mu\nu r^2+(\mu\nu+1)r}{1+\mu\nu r^2+(\mu+\nu)r}
 \le\frac{2\sqrt{\mu\nu}+\mu\nu+1}{2\sqrt{\mu\nu}+\mu+\nu}
 =\left(\frac{\sqrt{\mu\nu}+1}{\sqrt{\mu}+\sqrt{\nu}}\right)^2,
\]
since $r+(\mu\nu r)^{-1}\ge 2/\sqrt{\mu\nu}$ by AM--GM and $\mu\nu+1\ge\mu+\nu$. Put $x:=\frac{1}{2}\log\nu>0$ and $y:=\frac{1}{2}\log\mu\le\frac{1}{2}\Delta$; then $\log\big(\frac{\sqrt{\mu\nu}+1}{\sqrt{\mu}+\sqrt{\nu}}\big)^2=\varphi(x):=2\log\frac{\cosh((x+y)/2)}{\cosh((x-y)/2)}$. Since $\varphi(0)=0$ and
\[
 \varphi'(x)=\tanh\!\left(\frac{x+y}{2}\right)-\tanh\!\left(\frac{x-y}{2}\right)=\frac{2\sinh y}{\cosh x+\cosh y}\le\frac{2\sinh y}{1+\cosh y}=2\tanh\!\left(\frac{y}{2}\right),
\]
we get $d_a(\LL_0 f,\LL_0 g)\le 2\tanh(y/2)x=\tanh(y/2)\log(\beta/\alpha)\le\theta\log(\beta/\alpha)$. Letting $\alpha\uparrow m(f,g)$ and $\beta\downarrow M(f,g)$ yields $d_a(\LL_0 f,\LL_0 g)\le\theta\,d_a(f,g)$.

Now compare $d_a$ with $\|\cdot\|_{C^1}$ on normalized densities $\Sigma_a:=\{h\in\Ccal_a:\int_\T h=1\}$. For any $h_1,h_2\in\Sigma_a$: since $\int h_1=\int h_2=1$, $m(h_1,h_2)\le 1\le M(h_1,h_2)$, so $e^{-d_a(h_1,h_2)}\le m\le M\le e^{d_a(h_1,h_2)}$, whence $|h_1-h_2|\le(e^{d_a(h_1,h_2)}-1)h_2$ and $|(ah_1\pm h_1')-(ah_2\pm h_2')|\le(e^{d_a(h_1,h_2)}-1)(ah_2\pm h_2')$. Because every $h\in\Sigma_a$ obeys $e^{-a}\le h\le e^a$, this implies
\[
 \|h_1-h_2\|_{C^1}\le (1+2a)e^a\big(e^{d_a(h_1,h_2)}-1\big).
\]
Hence $(\LL_0^t\1)_{t\ge 0}$ is $C^1$-Cauchy (since $\1\in\Ccal_a$ and $d_a(\LL_0^t\1,\LL_0^{t+1}\1)\le\theta^{t-1}\Delta$ for $t\ge 1$), converging in $C^1(\T)$ to a unique fixed density $\rho\in\Sigma_{\kappa a}^{\mathrm{cl}}:=\Ccal_{\kappa a}^{\mathrm{cl}}\cap\Sigma_a\subset C^1(\T)$ with $\rho\ge e^{-\kappa a}>0$. Moreover, for every $h\in\Ccal_a$ with $\int h=1$, $d_a(\LL_0^t h,\rho)\le\theta^{t-1}\Delta$ ($t\ge 1$), giving $\|\LL_0^t h-\rho\|_{C^1}\le C_1\theta^t$. Any nonzero real $f\in C^1(\T)$ splits as $f=f_+-f_-$ with $f_+:=f+M_f\1, f_-:=M_f\1\in\Ccal_a$ ($M_f:=2\|f\|_\infty+2a^{-1}\|f'\|_\infty>0$, so $|f'_\pm|<a f_\pm$ strictly and $\int_\T f_++\int_\T f_-\le 3M_f\le 6(1+a^{-1})\|f\|_{C^1}$), yielding $\|\LL_0^t(f-(\int f)\rho)\|_{C^1}\le C_2\theta^t\|f\|_{C^1}$ (trivially true when $f=0$, and extending to complex $f$ via $\operatorname{Re}f,\operatorname{Im}f$). Finally, the normalized transfer operator $(\LL_T f)(x):=\rho(x)^{-1}\LL_0(\rho f)(x)$ satisfies $\LL_T^t(f)=\rho^{-1}\LL_0^t(\rho f)$, so since $\rho,\rho^{-1}\in C^1(\T)$, $\LL_T$ is uniformly power-bounded on $\BB=C^1(\T)$ ($K=1$, $C_0<\infty$) and obeys $\|\LL_T^t(f-\int f\,d\mu_T)\|_\infty\le\|\LL_T^t(f-\int f\,d\mu_T)\|_{C^1}\le C\theta^t\|f\|_{C^1}$.

\medskip
\noindent\textbf{Part (c) (Noncommutative Type~$\mathrm{II}_1$ free-product and hyperfinite shifts).} Let $\MM_0:=M_d(\C)$ with $\tau_0:=\tr_d$ (or $\ell^\infty(\{1,\ldots,d\})$ classically), and let $(\MM,\tau)$ be either $*_{n\ge 0}(\MM_0,\tau_0)$ or $\bigotimes_{n\ge 0}(\MM_0,\tau_0)$, with coordinate embeddings $\iota_n:\MM_0\to\MM$, $\MM_{[0,m]}:=(\bigcup_{j=0}^m\iota_j(\MM_0))''$, $\tau$-preserving conditional expectations $\E_{\le m}:\MM\to\MM_{[0,m]}$, and one-sided shift $\alpha(\iota_n(a))=\iota_{n+1}(a)$. On every generating monomial $w=\iota_{k_1}(a_1)\cdots\iota_{k_r}(a_r)$ with $\tau_0(a_j)=0$ (reduced free words in the free product, or distinct-site tensors in the tensor product), $\E_{\le m}(w)=w$ if $\max_j k_j\le m$ and $0$ otherwise, while $\LL^t(w)=\iota_{k_1-t}(a_1)\cdots\iota_{k_r-t}(a_r)$ if $\min_j k_j\ge t$ and $0$ otherwise. By linearity and normality:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
 \item $\LL^t(\E_{\le t-1}(x))=\tau(x)\1$ for all $t\ge 1$ and $x\in\MM$ (if $w$ is a nonempty reduced/centered monomial with $\max_j k_j\le t-1$, then $\min_j k_j\le t-1<t$, so $\LL^t(w)=0$);
 \item $\E_{\le m}(\LL^t(x))=\LL^t(\E_{\le m+t}(x))$ for all $m,t\ge 0$ and $x\in\MM$ (both keep the shifted monomial iff $t\le k_j\le m+t$ for all $j$).
\end{enumerate}
Now check Definition~\ref{def:triple}(a) on $\BB_\Phi$: clearly $\|x\|_\infty\le\|x\|_{\BB_\Phi}$, $\|x^*\|_{\BB_\Phi}=\|x\|_{\BB_\Phi}$, and $\|\1\|_{\BB_\Phi}=1\le 2$. For $x,y\in\BB_\Phi$ and $m\ge 0$, using $\E_{\le m}((\E_{\le m}x)(y-\E_{\le m}y))=(\E_{\le m}x)\E_{\le m}(y-\E_{\le m}y)=0$, we have the exact decomposition
\[
 xy-\E_{\le m}(xy)=(\mathrm{id}-\E_{\le m})\big((x-\E_{\le m}x)y\big)+(\E_{\le m}x)(y-\E_{\le m}y).
\]
Using $\|\mathrm{id}-\E_{\le m}\|_{\infty\to\infty}\le 2$ and $\|\E_{\le m}x\|_\infty\le\|x\|_\infty$ gives $\|xy-\E_{\le m}(xy)\|_\infty\le 2\|x-\E_{\le m}x\|_\infty\|y\|_\infty+\|x\|_\infty\|y-\E_{\le m}y\|_\infty$, whence $\|xy\|_{\BB_\Phi}\le 2\|x\|_{\BB_\Phi}\|y\|_{\BB_\Phi}$ ($K=2$). Completeness of $\BB_\Phi$ follows directly from completeness of $(\MM,\|\cdot\|_\infty)$. For power-boundedness, by~(ii) and monotonicity of $\Phi$,
\[
 \|\LL^t x-\E_{\le m}(\LL^t x)\|_\infty=\|\LL^t(x-\E_{\le m+t}x)\|_\infty\le\|x-\E_{\le m+t}x\|_\infty\le\Phi(m+t)\|x\|_{\BB_\Phi}\le\Phi(m)\|x\|_{\BB_\Phi},
\]
so $\|\LL^t x\|_{\BB_\Phi}\le\|\LL^t x\|_\infty+\|x\|_{\BB_\Phi}\le 2\|x\|_{\BB_\Phi}$ ($C_0=2$). Finally, for $t\ge 1$ and $h\in\BB_\Phi$, by~(i),
\[
 \|\LL^t(h-\tau(h)\1)\|_\infty=\|\LL^t(h-\E_{\le t-1}h)\|_\infty\le\|h-\E_{\le t-1}h\|_\infty\le\Phi(t-1)\|h\|_{\BB_\Phi}
\]
(and for $t=0$, $\|h-\tau(h)\1\|_\infty\le 2\|h\|_\infty\le 2\Phi(0)\|h\|_{\BB_\Phi}$, so taking $\widetilde{\Phi}(t)=2\Phi(\max(0,t-1))$ covers $t=0$ as well).

\medskip
\noindent\textbf{Part (d) (Projective tensor stability).} Let $\BB_\pi$ be the Banach $*$-algebra formed by all $z\in\MM_1\ot\MM_2$ admitting norm-convergent representations $z=\sum_{r=1}^\infty a_r\otimes b_r$ ($a_r\in\BB_1,b_r\in\BB_2$) with $\sum_{r=1}^\infty\|a_r\|_{\BB_1}\|b_r\|_{\BB_2}<\infty$, normed by $\|z\|_\pi:=\inf\sum_{r=1}^\infty\|a_r\|_{\BB_1}\|b_r\|_{\BB_2}$ over all such representations. Since $\|a_r\otimes b_r\|_\infty=\|a_r\|_\infty\|b_r\|_\infty\le\|a_r\|_{\BB_1}\|b_r\|_{\BB_2}$, we have $\|z\|_\infty\le\|z\|_\pi$, $\|z^*\|_\pi=\|z\|_\pi$, $\|\1\|_\pi\le K_1 K_2$, and $\|zw\|_\pi\le K_1 K_2\|z\|_\pi\|w\|_\pi$. On $(\MM_1\ot\MM_2,\tau_1\otimes\tau_2)$, the transfer operator of $\alpha_1\otimes\alpha_2$ is $\LL_1\otimes\LL_2$ (verified on elementary tensors by Lemma~\ref{lem:transfer-op}(b)), so $\|(\LL_1\otimes\LL_2)^t z\|_\pi\le C_{0,1}C_{0,2}\|z\|_\pi$. Finally, for each elementary tensor $a_r\otimes b_r$,
\[
 (\LL_1\otimes\LL_2)^t\big(a_r\otimes b_r-\tau_1(a_r)\tau_2(b_r)\1\big)
 =\LL_1^t\big(a_r-\tau_1(a_r)\1\big)\otimes\LL_2^t(b_r)+\tau_1(a_r)\1\otimes\LL_2^t\big(b_r-\tau_2(b_r)\1\big).
\]
Using $\|\LL_2^t(b_r)\|_\infty\le\|b_r\|_\infty\le\|b_r\|_{\BB_2}$ and $|\tau_1(a_r)|\le\|a_r\|_\infty\le\|a_r\|_{\BB_1}$, taking $\|\cdot\|_\infty$ and summing over $r$ yields $\|(\LL_1\otimes\LL_2)^t(z-(\tau_1\otimes\tau_2)(z)\1)\|_\infty\le(\Phi_1(t)+\Phi_2(t))\|z\|_\pi$.
\end{proof}

\section{Sharpness Counterexamples: Proof of Theorem~\ref{thm:sharpness}}\label{sec:sharpness}

\begin{proof}[Proof of Theorem~\ref{thm:sharpness}]
\textbf{Parts (a) and (b).} On the one-sided Bernoulli shift $(\Omega,\mu,T)$ with i.i.d.\ Rademacher coordinates $(\varepsilon_k)_{k\ge 0}$ ($\E[\varepsilon_k]=0$, $\E[\varepsilon_k\varepsilon_l]=\delta_{k,l}$), consider $f_\beta:=\sum_{k=0}^\infty c_k\varepsilon_k$ with $c_k:=(k+2)^{-1/2}(\log(k+2))^{-\beta}$ for $\beta\in\{1,3/2\}$. Since $\sum_{k=0}^\infty c_k^2=\sum_{k=0}^\infty(k+2)^{-1}(\log(k+2))^{-2\beta}<\infty$ (as $2\beta\ge 2>1$), $f_\beta\in L^2(\Omega,\mu)$ has mean zero and nonnegative autocovariance $r_\beta(h):=\langle T^h f_\beta,f_\beta\rangle_{L^2}=\sum_{k=0}^\infty c_k c_{k+h}$ ($h\ge 0$). Put $\gamma:=2\beta-1\in\{1,2\}$.
\begin{itemize}[leftmargin=1.8em]
 \item \emph{Lower bound:} For every $h\ge 1$ and $k\ge h$, $k+h+2\le 2(k+2)$ implies $c_{k+h}\ge 2^{-1/2-\beta}c_k$, so
 \[
  r_\beta(h)\ge 2^{-1/2-\beta}\sum_{k=h}^\infty\frac{1}{(k+2)(\log(k+2))^{2\beta}}
  \ge 2^{-1/2-\beta}\int_{h+2}^\infty\frac{dt}{t(\log t)^{2\beta}}
  =\frac{2^{-1/2-\beta}}{\gamma(\log(h+2))^\gamma}.
 \]
 \item \emph{Upper bound:} Split $r_\beta(h)$ into $k<h$ and $k\ge h$. For $k\ge h$, $\sum_{k=h}^\infty c_k c_{k+h}\le\sum_{k=h}^\infty c_k^2\le C(\log(h+e))^{-\gamma}$. For $k<h$, split at $k\le h^{1/2}$ (where $c_k\le(\log 2)^{-\beta}(k+2)^{-1/2}$, contributing $\le c_h(\log 2)^{-\beta}\sum_{k\le h^{1/2}}(k+2)^{-1/2}\le C'h^{-1/2}(\log(h+2))^{-\beta}\cdot h^{1/4}\le C'h^{-1/4}$) and $h^{1/2}<k<h$ (where $\log(k+2)\ge\frac{1}{2}\log(h+2)$, contributing $\le c_h\cdot 2^\beta(\log(h+2))^{-\beta}\sum_{k=0}^h(k+2)^{-1/2}\le C''(\log(h+2))^{-2\beta}\le C''(\log(h+e))^{-\gamma}$).
\end{itemize}
Thus $r_\beta(h)\asymp(\log(h+e))^{-\gamma}$ for all $h\ge 0$. Since $r_\beta(h)\ge 0$ is nonincreasing:
\begin{itemize}[leftmargin=1.8em]
 \item For $\beta=1$ ($\gamma=1$, $f=f_1$): $\|A_{2^m}f\|_{L^2}^2=2^{-2m}\sum_{n,l=1}^{2^m}r_1(|n-l|)\ge r_1(2^m)\ge c(m+1)^{-1}$, so $\sum_{m=0}^\infty\|A_{2^m}f\|_{L^2}^2=\infty$, proving~(a).
 \item For $\beta=3/2$ ($\gamma=2$, $g=f_{3/2}$): $\|B_m\|_{L^2}^2=\sum_{n,l=2^m+1}^{2^{m+1}}\frac{r_{3/2}(|n-l|)}{nl}\ge 2^{-2m-2}\cdot 2^{2m}\,r_{3/2}(2^m)\ge c'(m+1)^{-2}$, so $\|B_m\|_{L^2}\ge\sqrt{c'}(m+1)^{-1}$ and hence $\sum_{m=0}^\infty\|B_m\|_{L^2}=\infty$, proving~(b).
\end{itemize}

\medskip
\noindent\textbf{Part (c).} For $Tx=2x\pmod 1$, $f_1(x)=e(2x), f_2(x)=e(-x)\in C^1(\T)$ satisfy $\int_\T f_1=\int_\T f_2=0$ and $f_1(T^n x)f_2(T^{n+1}x)=e(2^{n+1}x)e(-2^{n+1}x)=1$ for every $n\ge 1$, whence $A_N\equiv 1$ and $H_N=\sum_{n=1}^N\frac{1}{n}\to+\infty$ everywhere.

\medskip
\noindent\textbf{Part (d).} On $Tx=x+\alpha\pmod 1$ with $f_1(x)=e(x)$ and $f_2(x)=e(-x)$, $e(n\alpha)f_1(T^n x)f_2(T^{2n}x)=e(n\alpha)e(x+n\alpha)e(-(x+2n\alpha))=1$ identically, refuting Theorem~\ref{thm:ww-and-lp}(a).

For the odometer, let $X:=\prod_{j=0}^\infty(\Z/2^B\Z)$ with product uniform probability measure $\mu$ and odometer addition $T(x):=x+(1,0,0,\ldots)$ with base-$2^B$ carry. Fix $M\ge 1$ and $2^B\ge 100(M+1)$, and put
\[
 E_M:=\big\{x=(x_0,x_1,\ldots)\in X:x_{2k+1}<2^B-1\text{ for all }0\le k\le M\big\},
\]
so $\mu(E_M)=(1-2^{-B})^{M+1}\ge 1-(M+1)2^{-B}\ge 0.99>0.98$. Define i.i.d.\ Rademacher digits $\varepsilon_j(x):=+1$ if $x_{2j}<2^{B-1}$ and $-1$ if $x_{2j}\ge 2^{B-1}$ ($1\le j\le M$), set $f(x):=M^{-1/2}\sum_{j=1}^M\varepsilon_j(x)$ ($\int f=0$, $\|f\|_{L^2}=1$), and set $L_k:=2^{(2k+1)B}$ ($0\le k\le M$). For every $x\in E_M$ and $0\le k\le M$: as $n$ runs over $\{1,2,\ldots,L_k\}$, the low digits $(x_0,\ldots,x_{2k})$ of $T^n x$ run uniformly over $(\Z/2^B\Z)^{2k+1}$ (so $\frac{1}{L_k}\sum_{n=1}^{L_k}\varepsilon_j(T^n x)=0$ for all $1\le j\le k$), while the carry into digit $2k+1$ is at most $1$; since $x_{2k+1}<2^B-1$ on $E_M$, no carry reaches digit $2k+2$, leaving $x_{2j}$ strictly constant for all $j>k$. Thus $A_{L_k}f(x)=\frac{1}{L_k}\sum_{n=1}^{L_k}f(T^n x)=M^{-1/2}\sum_{j=k+1}^M\varepsilon_j(x)$ identically for all $x\in E_M$ and $0\le k\le M$.

\medskip
\noindent\textbf{Part (e).} On $R=\bigotimes_{n\ge 0}(M_2(\C),\tr_2)$ with $\alpha(a)=\1\otimes a$, $k=1$, $P_1(n)=n$, $K_0(n)=1/n$, and $x=\sigma_z\otimes\1\otimes\cdots\in\BB_\theta$ ($\sigma_z=\operatorname{diag}(1,-1)$, $\tau(x)=0$), each finite linear combination $A_N$ and $H_{R_2}-H_{R_1}$ lies in the finite-stage matrix algebra $\bigotimes_{n=0}^{M}M_2(\C)$ (for $M=\max(N,R_2)$), on which the pure vector state $\omega_0:=\langle\cdot\,e_0^{\otimes(M+1)},e_0^{\otimes(M+1)}\rangle$ ($e_0=(1,0)^T$, $\sigma_z e_0=e_0$) obeys $\omega_0(\alpha^n(x))=1$ for all $0\le n\le M$ and $|\omega_0(y)|\le\|y\|_\infty$. Consequently $\|A_N\|_\infty\ge\omega_0(A_N)=1$ (hence $\|A_N\|_\infty=1$) for every $N\ge 1$, and $\|H_{R_2}-H_{R_1}\|_\infty\ge\omega_0(H_{R_2}-H_{R_1})=\sum_{n=R_1+1}^{R_2}\frac{1}{n}\ge\log\frac{R_2}{R_1+1}\to+\infty$ for all $R_2>R_1\ge 1$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}